\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Fourier liberation and matrix models for graph symmetries}
\author{GPT 6.3 and Teo 2.1}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the quantum symmetries of a finite graph which can be obtained by enlarging its classical tori. The cyclic Fourier tori give a quantum group determined by the classical permutation group, having the same orbitals as this group, and admitting an inner faithful balanced matrix model. Even with the cyclic part fixed, cyclic Fourier liberation and existence of balanced models for the full group are undecidable. We construct a graph on 20 vertices where the classical and quantum orbitals agree but cyclic Fourier liberation fails, and a graph on 114 vertices having quantum symmetry but no nonclassical group dual symmetry. Both graphs have stationary models at height 1. We also obtain the odd order minimum 243 in the Frucht problem for group duals. For trees we prove Fourier liberation using only pairs, and obtain the sharp upper bound 2 for the height of the universal inner faithful balanced model. We prove that $L\wr_* S_4^+$ is generated by $S_4^+$ and one copy of $L$, and compute the universal Hopf images of free wreath products by $S_r^+$ for $r\geq4$ by means of amalgamation.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
Let $X$ be a finite simple graph, with adjacency matrix $d$. Its automorphism group $G(X)$ has a quantum analogue $G^+(X)$, obtained by imposing the relation $du=ud$ on the universal magic matrix of Wang \cite{wang}. We use the universal $C^*$-algebras of the compact quantum groups. Given an automorphism $\sigma$, we can Fourier transform on its cycles. In the new basis $\sigma$ is diagonal. Keeping the diagonal form but allowing arbitrary quantum symmetries of $X$ gives a group dual $T_\sigma$ containing $\sigma$.

How much of $G^+(X)$ do we obtain in this way? As explained in \cite{toral}, we have
\[
 G(X)\subset G_{cyc}(X)=\langle T_\sigma\mid\sigma\in G(X)\rangle
 \subset G^+(X)_{tor}\subset G^+(X).
\]
We call the group dual subgroups tori. Allowing all finite abelian groups as Fourier blocks gives $G^+(X)_{tor}$, generated by all the tori. We call the inclusion $G(X)\subset G^+(X)$ a cyclic Fourier liberation when $G_{cyc}(X)=G^+(X)$.

Schmidt \cite{schmidt} showed that 2 nontrivial automorphisms with disjoint supports give quantum symmetry. For the group dual formulation see \cite{maximal}. We have a converse for the cyclic part.

\begin{introthm}
The group $G_{cyc}(X)$ depends only on the permutation group $G(X)$ and has the same orbitals as $G(X)$. It is nonclassical precisely when $G(X)$ contains $2$ nonidentity elements with disjoint supports. In this case it is infinite.
\end{introthm}

Following \cite{dual,models}, call a matrix representation balanced if the normalized traces of the coordinates agree with their Haar integrals. Its height is its dimension divided by the least common multiple of the orbit sizes.

\begin{introthm}
Every $G_{cyc}(X)$ admits an inner faithful balanced representation of finite dimension. Even for connected graphs with $G_{cyc}(X)=\widehat{\mathbb Z_2*\mathbb Z_2}$ and $G^+(X)$ a single Fourier torus, it is undecidable whether we have cyclic Fourier liberation, and whether a balanced point of $G^+(X)$ exists at a prescribed height, or at some finite height.
\end{introthm}

Inner faithfulness means that the representation does not factor through a proper quantum subgroup. The undecidability assertions follow from the Adian--Rabin theorem of van Dobben de Bruyn and Slofstra \cite{adian}. In our construction every matrix representation factors through the cyclic part, whether or not this part is the full group.

The recent Frucht theorem of McCarthy \cite{jp} identifies exactly the group duals occurring as full graph symmetry groups, by means of homogeneous modular solution groups. Its proof also gives information about the individual tori of an arbitrary graph. We obtain the following answer to the question following Proposition 9.3 there.

\begin{introthm}
If a finite homogeneous modular solution group has a nonabelian solvable quotient, its order is divisible by $p^5$ for some prime $p$. The least odd order of a nonabelian finite group whose dual is the full quantum automorphism group of a graph is $243$.
\end{introthm}

For abelian $G(X)$ we reduce cyclic Fourier liberation to a question about intersections of normal subgroups, once the orbitals agree. On 10 vertices both inclusions around $G_{cyc}(X)$ can be strict. McCarthy \cite[Theorem 7.2]{jp} obtained the minimum order 32 in the nonabelian Frucht problem, attained by the Mermin--Peres solution group. We realize the same group on 20 vertices using the 5 equations of \cite[Proposition 9.3]{jp} over the binary field. The first obstruction is a triple of characters.

\begin{introthm}
There is a connected graph on $20$ vertices with the same classical and quantum orbitals, with $G(X)=G_{cyc}(X)\simeq\mathbb Z_2^4$ and $G^+(X)$ the dual of the extraspecial group of order $32$ of plus type. The first difference between the fixed spaces occurs in tensor degree $3$.
\end{introthm}

At the end of Section 6 of \cite{toral} the question was raised whether every ordinary graph with quantum symmetry has some nonclassical group dual symmetry. The following construction answers this question.

\begin{introthm}
There is a connected graph $Y$ on $114$ vertices with $G^+(Y)_{tor}=G(Y)\simeq\mathbb Z_2^8$. The function algebra of $G^+(Y)$ is
\[
  C(G^+(Y))\simeq C(\mathbb Z_2^8)\oplus M_{16}(\mathbb C)
\]
as a $C^*$-algebra. Every proper quantum subgroup of $G^+(Y)$ is classical. Both graphs in Theorems D and E have inner faithful and stationary models at height $1$.
\end{introthm}

We use the quantum isomorphic graphs associated to the magic square by Atserias, Man\v cinska, Roberson, \v S\'amal, Severini and Varvitsiotis \cite{atserias}, in the form studied by Roberson and Schmidt \cite{rs}. We add vertices to their disjoint union, indexed by pairs of local assignments, one in each component. This makes the 2 actions commute while preserving the quantum exchange. Changing one sign gives a quantum isomorphic graph with classical symmetry group $\mathbb Z_2^4\wr S_2$, whose twist gives $G^+(Y)$. We compute the full quantum isomorphism algebra between these graphs. It consists of $32$ copies of $M_4(\mathbb C)$, so the smallest matrix size for the isomorphism is $4$.

For trees, the recursion of van Dobben de Bruyn, Kar, Roberson, Schmidt and Zeman \cite{tree} leads to free wreath products $L\wr_* S_r^+$. The generation formula of \cite{models} applies at multiplicity $r\geq5$. The remaining problems already occur for 3 and 4 disjoint edges, with quantum groups $H_3^+$ and $H_4^+$. We solve them for arbitrary $L$.

\begin{introthm}
For every tree and every complete multipartite graph, the pair Fourier tori generate $G^+(X)$. The universal balanced model is inner faithful at height $2$, and this bound is sharp for trees. For a disjoint union of edges the universal flat model is inner faithful.
\end{introthm}

For 3 copies we use the action inside one copy together with an independent exchange of the other 2. For 4 copies we use the outer $S_4^+$ and just one inner copy. This settles the pair Fourier question of \cite{toral} for the cubic representation of $H_r^+$ in every dimension. For the quantum reflection groups we obtain
\[
 H_5^{s+}=\langle S_5,H_4^{s+}\rangle
\]
for all $s$, including $s=\infty$. This answers the question of Brannan, Chirvasitu and Freslon \cite[Remark 3.13]{bcf}. The bound $5$ is sharp, as shown in Corollary~\ref{reflection}.

In fact we obtain answers to both parts of Question 5.12 of \cite{models}. Write $L_u(m)$ for the Hopf image of the family of all balanced points of $L$ at height $m$. In what follows $L$ is a quantum permutation group and the action of the free wreath product is on $r$ copies of the given set.

\begin{introthm}
For $r\geq4$ we have $L\wr_* S_r^+=\langle S_r^+,L^{(1)}\rangle$, with $L^{(1)}$ acting on the first copy alone. At any height $m$ admitting balanced points of $L$, the formula
\[
 (L\wr_* S_r^+)_u(m)=L_u(m)\wr_* S_r^+
\]
holds precisely when no nontrivial group-like of $L_u(m)$ has the same scalar value at every such point.
\end{introthm}

The generation formula was known for $r\geq5$, and the Hopf image formula in that range when a point contains a character \cite{models}. In general we obtain the free wreath product with amalgamation of Freslon \cite{freslon}, identifying the copies of precisely these group-like elements. The obstruction occurs for the real Pauli group on 4 qubits. We construct a connected graph $Z$ for which the least height of an inner faithful universal balanced model on the disjoint union of $r$ copies runs through $1,3,3,2,2,\ldots$ as $r$ increases. We also compute this height for all complete multipartite graphs with equal part sizes and for all complete $r$-ary trees.

The paper is organized as follows. In Sections 1--2 we study cyclic Fourier tori and their matrix models. Sections 3--4 deal with abelian automorphism groups and the odd order question, and Sections 5--7 with the graphs on 20 and 114 vertices. In Sections 8--10 we prove the generation results for free wreath products and apply them to trees. In Sections 11--12 we compute the universal Hopf images and exhibit the scalar obstruction.

\medskip
{\em Acknowledgements}. We would like to thank Claude for a useful report on this paper.

\section{Cyclic Fourier tori}

On a cycle of length $n$ we can use the functions $x\to w^{kx}$, with $w=e^{2\pi i/n}$ and $0\leq k<n$. They are eigenvectors for the cyclic permutation, and are closed under multiplication.

Consider more generally a partition of the vertex set into finite abelian groups, with any choice of labels, and let $F$ have the normalized characters on the parts as columns. On imposing that $F^*uF$ is diagonal, its diagonal entries are group-like. We denote the resulting quantum subgroup by $T(F)$.

\begin{prop}\label{four}
Let $B_i$ be the character group of part $i$. The discrete group $\Gamma$ of $T(F)$ is the free product of the $B_i$ with the identifications
\[
 g_{i,\chi}=g_{j,\psi}\quad\text{when}\quad (F^*dF)_{i\chi,j\psi}\ne0
\]
between their elements. Equivalently, writing $H_i$ for the image of $B_i$ in $\Gamma$, we have the universal amalgam of the $H_i$ along all their pairwise intersections.
\end{prop}
\begin{proof}
The block indicator has degree one, being a homogeneous idempotent. Multiplication and involution of characters give the group relations in $B_i$, and multiplication between blocks is zero. The remaining relations are the indicated entries of the commutation with adjacency, as in \cite{toral}. For the second assertion, the maps from $B_i$ into the amalgam via $H_i$ satisfy all the original identifications. They give an inverse to the natural map of the amalgam onto $\Gamma$. This is the amalgamation argument of McCarthy \cite{jp} applied to the diagonal presentation.
\end{proof}

All group duals in $G^+(X)$ are contained in such tori. Indeed, in a grading of the vertex algebra, split it by the minimal projections of its neutral part. On each resulting block a homogeneous vector of norm 1 has modulus 1, since its modulus is constant. Each degree space there is a line, and the degrees form a finite abelian group. Normalizing at a point identifies the homogeneous functions with the characters on a finite abelian group, as in Bichon \cite{bichon} and \cite{toral}.

We now take the cycles of $\sigma\in G(X)$ as parts. Evaluation at $\sigma$ is faithful on each cyclic factor $B_i$, so $H_i=B_i$ up to the canonical identification. We recall from \cite{toral} why taking these particular tori gives all cyclic Fourier tori. Even when a cyclic factor has lost order, choose a faithful character on each of the actual cyclic $p$-subgroups of the $H_i$, in order of increasing size, extending the character on the subgroup of index $p$. Multiplying over the primes gives compatible characters on the $H_i$, hence a character of $\Gamma$. On each original part its permutation is a translation of order $|H_i|$. The action there is circulant with nonzero entries precisely on the differences divisible by $|B_i|/|H_i|$, by the Fourier sum. Thus the cycles of the translation are the actual orbits and their Fourier bases still diagonalize the action.

The following description will be useful twice. Let $V$ consist of the distinct nontrivial cyclic subgroups of prime power order contained in the $H_i$. Write $p_v$ for the prime at $v$. A vertex of order greater than $p_v$ has a parent $v^-$, the subgroup of index $p_v$. For order $p_v$ use the trivial subgroup as parent. Join 2 distinct vertices in a graph $L$ when both are contained in some $H_i$. Thus comparable vertices are joined. Choose generators $x_v$ with $x_v^{p_v}=x_{v^-}$, starting with $x_1=1$ for the trivial subgroup.

\begin{lem}\label{digits}
For the torus of $\sigma$ we have
\[
 \Gamma=\langle x_v\ (v\in V)\mid x_v^{p_v}=x_{v^-},\
 [x_v,x_w]=1\ (v\sim_L w)\rangle .
\]
In $A=\Gamma_{ab}$ every element has a unique expression $\sum_v n_v\bar x_v$ with $0\leq n_v<p_v$. The map to $A$ is injective on the union of the $H_i$.
\end{lem}
\begin{proof}
Within each cyclic group the primary decomposition gives exactly the chains of powers and the commutations between the chains. Its intersection with any other group is generated by the common primary subgroups. Proposition~\ref{four} now gives the presentation.

In the abelianization reduce the coefficients from the largest orders downwards, carrying multiples of $p_v$ to the parent. The triangular relation matrix has determinant $\prod_v p_v$ in absolute value, proving uniqueness. An element of $H_i$ uses only digits belonging to $H_i$. If 2 such expressions from different groups agree in $A$, they therefore give the very same product of powers of common generators in $\Gamma$.
\end{proof}

For a magic action the orbital relation on ordered pairs is given by $(i,k)\sim(j,l)$ when $u_{ij}u_{kl}\ne0$. Equivalently the matrices constant on orbitals are the matrices commuting with $u$, by multiplying the commutation equation by entries of $u$ on both sides and using row and column orthogonality. See Lupini, Man\v cinska and Roberson \cite{lmr}.

\begin{thm}\label{orbitals}
The cyclic Fourier group of $X$ has the same orbitals as $G(X)$. Graphs on the same set having the same classical permutation group have the same cyclic Fourier group.
\end{thm}
\begin{proof}
In the Fourier basis a complex matrix commutes with the torus precisely when its entries between different weights vanish. It commutes with the classical points of the torus precisely when the same holds after passing to $A$, since characters separate points of $A$. Lemma~\ref{digits} says these 2 tests agree. Hence every matrix commuting with $G(X)$ commutes with each $T_\sigma$, and thus with their join. The converse follows by inclusion.

For a second graph with the same group, its adjacency matrix is one of these commuting matrices. Each $T_\sigma$ of the first graph therefore acts on the second and is still diagonal in the prescribed basis. Interchanging the graphs gives equality for each $\sigma$.
\end{proof}

We next determine when the first inclusion in the introduction is strict. The prime power subgroups of largest interest here are the maximal ones under inclusion in $V$.

\begin{thm}\label{disjoint}
We have $G_{cyc}(X)\ne G(X)$ precisely when there are $2$ nonidentity automorphisms with disjoint supports. In this case $G_{cyc}(X)$ contains the dual of $\mathbb Z_p*\mathbb Z_q$ for some primes $p,q$, possibly equal.
\end{thm}
\begin{proof}
If all $T_\sigma$ are classical, their join is $G(X)$. For a nonclassical $T_\sigma$ there must be 2 nonadjacent vertices in $L$, by the presentation. Enlarge both to maximal vertices $v,w$. They remain distinct and nonadjacent, since membership in any $H_i$ passes to subgroups. Send $x_v,x_w$ to the generators of $\mathbb Z_{p_v}*\mathbb Z_{p_w}$ and all other generators to $1$. Maximality ensures the power relations, and nonadjacency ensures the commutations. Each cycle sees at most one generator. The 2 separate classical rotations obtained by taking a primitive character on one factor and the trivial character on the other have disjoint supports.

Conversely, take powers of the given automorphisms to reduce their orders to primes $p,q$. Use on their supports the 2 separate cyclic actions with coefficients in the free product. Between the supports each adjacency block is invariant under either of the rotations separately, so the 2 actions intertwine this block also in the free product. Within each support we have ordinary automorphisms. This is the construction of Schmidt \cite{schmidt}, diagonal in the cycle basis of the product permutation. The 2 generators occur as weights, so it gives the claimed subgroup. Its discrete group is infinite by reduced words.
\end{proof}

In particular if $G^+(X)$ is finite, then $G_{cyc}(X)=G(X)$. For finite quantum symmetry one must go beyond cyclic Fourier matrices even to see the first nonclassical torus, if such a torus exists.

\section{Matrix models for the cyclic part}

For a discrete group dual, a matrix representation of the function algebra is a unitary representation of the discrete group. Its Hopf image is the dual of the image group. Thus inner faithfulness amounts to faithfulness of the unitary representation. We first construct such representations for the cyclic tori, without a balance condition.

With $V,L$ as in Lemma~\ref{digits}, consider the graph product
\[
 P=\langle y_v\ (v\in V)\mid y_v^{p_v}=1,\ [y_v,y_w]=1\ (v\sim_L w)\rangle.
\]
Compared with $\Gamma$ we have kept the same commutations and removed the carries in the power relations. Although the abelianizations can change, we have the following result.

\begin{thm}\label{carry}
For every cyclic Fourier torus $T_\sigma=\widehat\Gamma$ we have an isomorphism
\[
 [\Gamma,\Gamma]\simeq [P,P]
\]
with the commutator subgroup of the above graph product of groups of prime order.
\end{thm}
\begin{proof}
Write $B=P_{ab}=\prod_v\mathbb Z_{p_v}$. The digits of Lemma~\ref{digits} give a bijection $n:A\to B$ preserving zero. We use words as paths in the 2 abelianizations, starting at zero. For a path in $A$, replace a step $a\to a'$ labelled $x_v^{\pm1}$ by the word
\[
 \prod_w y_w^{n_w(a')-n_w(a)}
\]
in $P$, where the digits are taken as integers. Only $v$ and its successive parents can occur. They form a clique, so the order does not matter. The new path goes from $n(a)$ to $n(a')$.

This rule respects equality of words in $\Gamma$. Indeed the steps in a power relation change digits on a single chain. The steps in a commutation relation change digits on the union of 2 chains lying in one $H_i$, again a clique. In either case the product along the relation is trivial by telescoping, whatever the starting point. Inverse steps cancel as well. This gives a homomorphism on loops based at zero, namely on $[\Gamma,\Gamma]$.

Conversely, for a step $b\to b'$ labelled $y_v^{\pm1}$ in $B$, use the word
\[
 x_v^{b'_v-b_v}
\]
with representatives in $\{0,\ldots,p_v-1\}$. In particular the exponent can be $1-p_v$ when adding $1$. This takes $n^{-1}(b)$ to $n^{-1}(b')$. The power and commutation relations of $P$ are respected by telescoping on one or on 2 commuting generators. This gives the reverse homomorphism.

On a step of the first path the round trip gives a product on one chain with the same abelian image as $x_v^{\pm1}$. These elements are equal by injectivity on the cyclic subgroup. On a step of the second path the reverse rule changes just one digit at its endpoints, and the forward rule telescopes on its chain to give $y_v^{\pm1}$. This proves the assertion.
\end{proof}

For $\mathbb Z_4*_{\mathbb Z_2}\mathbb Z_4$ the graph is a path on 3 vertices, with $P=\mathbb Z_2\times(\mathbb Z_2*\mathbb Z_2)$. Both commutator subgroups are infinite cyclic.

\begin{lem}\label{unitary}
The group $P$ has a faithful unitary representation of dimension $2|V|$ for $V\ne\varnothing$. Consequently $\Gamma$ has one of dimension at most $2|V|\cdot |A|$ in this case.
\end{lem}
\begin{proof}
Embed each cyclic group as the rotations of the dihedral group of order $2p_v$. The induced embedding of graph products follows from the normal form of Green \cite{green}, since a reduced word stays reduced. The larger group is a Coxeter group with 2 reflections per vertex, exponent $p_v$ within a pair, exponent 2 between adjacent pairs and infinite exponent otherwise. This use of Coxeter groups for linearity is discussed by Januszkiewicz and \'Swi\k{a}tkowski \cite{js}.

Vary the geometric representation of Tits, for which we refer to Humphreys \cite[Chapter 5]{humph}. Let $D(t)$ have diagonal 1, entries $-\cos(\pi/p_v)$ within each pair, 0 between adjacent pairs and $-t$ otherwise. Use the reflections
\[
 s_i(\xi)=\xi-2(e_i^tD(t)\xi)e_i.
\]
The finite relations hold since the corresponding 2-dimensional forms are unchanged and nonsingular. At $t=1$ the representation is faithful, hence also for transcendental $t$, by polynomiality over the algebraic numbers. Near zero the invariant form is positive definite, by its blocks at zero.

By Theorem~\ref{carry} we can restrict to $[\Gamma,\Gamma]$ and induce to $\Gamma$. A kernel element fixes every coset and is detected on the identity coset. The index is $|A|$.
\end{proof}

The dimension in Lemma~\ref{unitary} is allowed to vary. For the related problem of prescribing the spectra of generators in a fixed dimension, see the work on quasi-flat representations and flat linearity of uniform groups in \cite{bc,uniform}.

We now return to matrix models. For a quantum permutation group $H$ on a set $I$, let $h$ denote its Haar state and $d_H$ the least common multiple of its orbit sizes. The $H$-balanced representations at height $m$ are the unital $*$-representations into $M_{md_H}(\mathbb C)$ satisfying
\[
 tr\,\rho(u_{ij})=h(u_{ij})=
 \begin{cases}1/|Hj|&i\in Hj,\\0&i\notin Hj,\end{cases}
\]
where $Hj$ denotes the orbit of $j$ and $tr$ is normalized. The formula follows by projecting onto the orbit constants. The universal Hopf image $H_u(m)$ is the smallest quantum subgroup through which all these representations factor, when they exist. A stationary model has a probability measure on the representations with average normalized trace equal to $h$ on the whole algebra.

\begin{thm}\label{balanced}
Write $K=G(X)$ and $H=G_{cyc}(X)$. There exists a balanced matrix representation of $H$ with Hopf image $H$. If $G^+(X)$ has the same vertex orbits as $K$, we have
\[
 H\subset G^+(X)_u(m)
\]
for some finite height $m$ and all its multiples.
\end{thm}
\begin{proof}
For each $\sigma\in K$ take the representation of Lemma~\ref{unitary}, using the counit for the trivial group. Pull back to $H$ and take the direct sum $\pi$. Its Hopf image contains every $T_\sigma$, hence equals $H$.

Let $\eta$ be the sum of evaluations at the elements of $K$. With $\Delta$ the coproduct, put
\[
 \rho=(\eta\otimes\pi)\Delta.
\]
The identity summand of $\eta$ retains $\pi$. The normalized trace matrix of $\eta$ on the coordinates is the projection onto the orbit constants, by Theorem~\ref{orbitals}. Right multiplication by the trace matrix of $\pi$ leaves this projection unchanged, since this matrix is doubly stochastic within the orbits. This proves balance by the convolution argument of \cite{models}. Under the orbit assumption the same representation pulled back to $G^+(X)$ is balanced there. Taking multiples proves the last assertion.
\end{proof}

For arbitrary abelian Fourier blocks the following consequence of van Dobben de Bruyn and Slofstra \cite[Corollary 4.9]{adian} gives an obstruction.

\begin{prop}\label{never}
There is a finite simple graph $X$ for which $G^+(X)$ is a single Fourier torus and there is no balanced matrix representation at any finite height.
\end{prop}
\begin{proof}
The graphs of \cite[Corollary 4.9]{adian} can be taken with $G^+(X)=\widehat\Gamma$ for $\Gamma$ infinite with only trivial finite dimensional representations. This follows from Corollary 2.12 and Proposition 4.1 there. By Section 1 the full group is a Fourier torus. Since the action is nontrivial, some diagonal coefficient has Haar integral strictly less than 1. Every matrix representation sends it to the identity.
\end{proof}

One can also exhibit a specific missing coordinate. Slofstra \cite{slofstra} constructs a binary solution group with a central involution $J\ne1$ killed by all finite dimensional unitary representations. In the homogenization of van Dobben de Bruyn, Roberson and Schmidt \cite[Lemma 5.4]{drs} the 2 added variables equal $J$. Their incidence construction, following Roberson and Schmidt \cite{rs}, gives each variable a pair of vertices, preserved by decoloring. For $J$ the flip coefficient $(1-J)/2$ has Haar integral $1/2$ and vanishes at every matrix point.

We can keep a nonclassical cyclic part throughout. Write $D=\mathbb Z_2*\mathbb Z_2$.

\begin{thm}\label{decide}
For connected finite graphs $X$ with
\[
 G(X)=\mathbb Z_2^2,\qquad G_{cyc}(X)=\widehat D,
\]
it is undecidable from the graph whether $G_{cyc}(X)=G^+(X)$, and whether $G^+(X)$ admits a balanced point at some finite height. For each fixed $m\geq1$ the existence of a balanced point at height $m$ is undecidable as well. This holds even when $G^+(X)$ is a single Fourier torus and every finite dimensional representation factors through $G_{cyc}(X)$.
\end{thm}
\begin{proof}
The proof of Theorem 4.10 of van Dobben de Bruyn and Slofstra \cite{adian} gives solution groups $\Gamma$ for which it is undecidable whether $\Gamma=1$ or $\Gamma$ is infinite with only trivial finite dimensional representations, given that one of these alternatives holds. Their Proposition 4.1, applied with $n=4$, gives an effective construction of a connected graph $A$ on at least 4 vertices with $G^+(A)=\widehat\Gamma$.

Take the complement $X$ of the disjoint union of $A$, an edge and a path on 3 vertices. This is connected. Complementation preserves the quantum group. The 3 components before complementation have sizes $|A|\geq4$, 2 and 3, so each is invariant. Indeed the matrix of reachability is preserved, since the supports of the powers of the adjacency matrix are unions of orbitals. Its row sums give the component sizes. The 3 actions are otherwise independent, giving
\[
 G^+(X)=\widehat{\Gamma*D}.
\]
All finite dimensional representations kill $\Gamma$. In particular the classical action consists of the 2 independent flips. Their product gives the Fourier torus $\widehat D$, and every cyclic Fourier torus fixes $A$ pointwise. This proves the assertions about the cyclic part.

If $\Gamma\ne1$, a nontrivial orbit on $A$ excludes balance as in Proposition~\ref{never}. If $\Gamma=1$, send the generators of $D$ to
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&t\\\bar t&0\end{pmatrix},\qquad t\in\mathbb T .
\]
Both traces vanish, giving balance at height 1. For $t$ of infinite order the representation is faithful on $D$ by reduced words. Averaging the normalized trace over the circle gives Haar, since odd words have trace zero and nontrivial even reduced words give nonconstant powers of $t$ on the diagonal. Thus in this case we even have inner faithfulness and stationarity at height 1. Taking $m$ copies of each representation gives the same conclusions at height $m$. In the other case no height works.
\end{proof}

The input in Theorem~\ref{decide} is the graph alone. In particular we cannot compute the quantum vertex orbits in general. In the graphs used in the proof, knowing whether all the vertices of $A$ are fixed would already decide whether $\Gamma=1$.

Suppose now that the quantum vertex orbits $O_1,\ldots,O_l$ are given along with the graph. For a prescribed height $m$ put
\[
 N=m\,{\rm lcm}(|O_1|,\ldots,|O_l|).
\]
We have to find a magic matrix $P$ over $M_N(\mathbb C)$ commuting with $d$ and satisfying, for $j\in O_a$,
\[
 Tr(P_{ij})=\begin{cases}
 N/|O_a|&i\in O_a,\\
 0&i\notin O_a.
 \end{cases}
\]
Writing out the real and imaginary parts gives a finite system of polynomial equations over the integers. Thus existence at the given height is decidable by Tarski's theorem \cite{tarski}. Testing successive heights with this extra information will find a point if one exists, but gives no stopping rule in case of nonexistence.

\section{Abelian automorphism groups}

Suppose the classical group $K=G(X)$ is abelian. We can describe separately the obstructions coming from ordered pairs and from higher tensor powers. For each orbit choose a point with stabilizer $K_i$. Identify the orbit with $K/K_i$ and put
\[
 H_i=\{\chi\in\widehat K\mid\chi|_{K_i}=1\}.
\]
Form the group $\Lambda$ by taking the free product of the $H_i$ and identifying their common elements in $\widehat K$. For $\sigma\in K$ let $N_\sigma$ be the normal subgroup of $\Lambda$ generated by all the $\chi\in H_i$ with $\chi(\sigma)=1$.

\begin{thm}\label{abel}
For abelian $K$, put $N=\bigcap_{\sigma\in K}N_\sigma$. We have
\[
 G_{cyc}(X)=\widehat{\Lambda/N}
 \ \subset\ \widehat\Lambda\ \subset\ G^+(X)
\]
in the orbit Fourier bases. The last inclusion is an equality precisely when the classical and quantum orbitals agree. Thus cyclic Fourier liberation is equivalent to orbital agreement and $N=1$.
\end{thm}
\begin{proof}
Consider the largest quantum permutation group preserving all the orbitals of $K$, that is, commuting with all matrices commuting with $K$. This includes the requirement of commuting with $d$. The orbit projections and all translations within each orbit, extended by zero off it, belong to these matrices. Thus the action is block diagonal, and diagonal in each character basis. In these bases the commutant of $K$ consists of all matrices supported on pairs of equal characters in $\widehat K$. Commuting with these matrices therefore identifies exactly the common weights. The universal presentation is that of $\Lambda$. Since this group contains $K$, its orbitals are exactly those of $K$.

By Theorem~\ref{orbitals} we can compute $T_\sigma$ inside $\widehat\Lambda$. In an orbit a character with $\chi(\sigma)=1$ is constant on each cycle, hence must have degree one. Conversely these requirements fix all the cycle indicators, since the indicated characters span the functions constant on cycles. Each character on a cycle is the restriction, up to scalar, of an orbit character, by extension of characters from a subgroup of a finite abelian group. Multiplication by the fixed cycle indicator therefore gives homogeneous cycle characters. This proves $T_\sigma=\widehat{\Lambda/N_\sigma}$. The join of group dual subgroups corresponds to the intersection of the quotient kernels, giving the result.
\end{proof}

In particular if each $K/K_i$ is cyclic and the orbitals agree, one Fourier torus suffices. Indeed the compatible faithful characters on the cyclic $H_i$ constructed in Section 1 define a classical point of $\widehat\Lambda$, hence an element $\sigma$ of $K$. For this point $N_\sigma=1$.

Here is an example where the cyclic part is itself nonclassical and still falls short. Write $V=\mathbb Z_2^r$ for $r\geq2$. Take the points of $V$ and $r+1$ pairs $A_1,\ldots,A_r,B$. Join $x\in V$ to point $x_i$ of $A_i$ and to both points of $B$. For now distinguish the sets by colors. For $r=2$ remove the colors and put an edge inside $A_2$ and inside $B$. The degrees on $V,A_1,A_2,B$ are respectively $4,2,3,5$, so these sets are distinguished in this connected graph on 10 vertices. For larger $r$ assign distinct positive lengths to the classes. At each point attach a path of the length assigned to its class. In the latter construction the original graph has minimum degree at least 2 and is recovered by successive deletion of leaves. The layers deleted at each step are invariant, and the paths carry the repeated action of their attachment points.

\begin{prop}\label{intermediate}
For these graphs we have
\[
 G(X)\subsetneq G_{cyc}(X)\subsetneq G^+(X)=\widehat{V*\mathbb Z_2}.
\]
All $3$ groups have the same orbitals. The discrete group of the middle dual contains a copy of $\mathbb Z^{2^r-1}$ of finite index.
\end{prop}
\begin{proof}
The incidences with $A_i$ make the coordinate signs on $V$ homogeneous with the weights of the corresponding pairs. These signs generate the functions on $V$, so their weights commute. The flip of $B$ is free, and conversely these relations suffice. The extra edges at $r=2$ impose no conditions. We have the claimed free product, with classical group $V\times\mathbb Z_2$. The weights in the union of the factors remain distinct after abelianization, giving the orbital assertion. Repeating the blocks on paths repeats the same weights.

Write $D=\langle s,t\mid s^2=t^2=1\rangle$. By Theorem~\ref{abel} the group of the cyclic part is the image in $D^{2^r-1}$ of all the maps
\[
 v\to s^{l(v)},\qquad b\to t
 \qquad(0\ne l\in V^*),
\]
where $b$ generates the last factor. Indeed any remaining map killing $b$ or $V$ factors through one of these. The image maps onto $D$. It meets the product of the rotation subgroups $\langle st\rangle$ in finite index there. In fact the elements $(vb)^2$ give twice the columns of the square matrix $(l(v))_{l,v\ne0}$ read over the integers. Its product with its transpose is $2^{r-2}(I+\mathbb I)$, with $\mathbb I$ the all-ones matrix, by counting simultaneous values 1. This gives the asserted rank. Finally $V*\mathbb Z_2$ has exponential growth by alternating nonzero letters of $V$ with $b$, whereas the image has polynomial growth.
\end{proof}

By \cite{dual} the cyclic part has finite stationary height and the full group has infinite stationary height. The free product result there gives an inner faithful point at height 1 for the full group, since balance on $V$ implies balance on its coordinate subgroups.

\section{The odd order question}

McCarthy \cite{jp} proves that a discrete group dual occurs as the full quantum automorphism group of a finite graph precisely when its discrete group is a homogeneous solution group over a finite cyclic ring. For a system $Mt=0$ modulo $m$, the group has generators $g_j$ with $g_j^m=1$. The generators occurring in a row commute and satisfy $\prod_j g_j^{M_{ij}}=1$ for that row.

The forward implication extends to individual tori as follows.

\begin{prop}\label{jpall}
Each $T(F)$ is dual to a homogeneous modular solution group. Thus every maximal group dual in $G^+(X)$ is isomorphic to the full quantum group of a finite graph.
\end{prop}
\begin{proof}
Use Proposition~\ref{four} and the multiplication table construction of McCarthy \cite[Proposition 4.2]{jp}. Take one variable for each distinct nonidentity element of the union of the $H_i$, with $t_1=0$. Impose $t_g+t_h=t_{gh}$ within each $H_i$, with any modulus $m\geq2$ divisible by all the exponents of the $H_i$. The solution group has exactly the multiplication tables of these abelian groups with their common letters identified. Indeed the table relations supply all the multiplications, and every row commutation already holds in the amalgam. Maximality gives equality with a $T(F)$ by Section 1, and the realization theorem of \cite{jp} applies.
\end{proof}

Recall the obstruction in \cite[Theorem 6.13]{jp}. If a finite nonabelian group $Q$ has abelian centralizers of all noncentral elements, it cannot be a quotient of a finite homogeneous modular solution group. To see this, put $Z=Z(Q)$. The maximal abelian subgroups intersect pairwise in $Z$, since each noncentral element belongs to its centralizer as unique maximal abelian subgroup. Take their free product amalgamated over $Z$. Each element of $Q$ has a preferred lift, multiplicative on commuting pairs. Thus a homomorphism from a solution group lifts by lifting its generators, since every row lies in one abelian subgroup. If the original map is onto, 2 generators have images in different maximal abelian subgroups outside $Z$. Modulo $Z$ their lifted product has infinite order in a free product, which proves the obstruction.

We need the following case of the work of Newman \cite{newman1,newman2} on just nonabelian groups, recalled in \cite[Proposition 2.11]{maximal}. Here is a proof using centralizers.

\begin{lem}\label{just}
Let $Q$ be finite, solvable and nonabelian, with every proper quotient abelian. Then either $Q$ has abelian centralizers of all nonidentity elements, or $Q$ is a $p$-group for some prime $p$.
\end{lem}
\begin{proof}
Every nontrivial normal subgroup contains $D=[Q,Q]$. Thus $D$ is minimal normal, and is elementary abelian by solvability. If $D$ is central, $Q$ is nilpotent of class 2. In its direct product decomposition into Sylow subgroups, projection onto a nonabelian factor would be a nonabelian quotient. Hence there is only one factor.

Suppose $D$ is not central. Then $Z(Q)=1$. The action on $D$ factors through the abelian group $Q/D$ and is irreducible. Choose $y$ acting nontrivially. Its fixed space is invariant under $Q$, hence zero. Thus $H=C_Q(y)$ meets $D$ trivially and is abelian. We have $Q=DH$, since for every $x$ we have $xyx^{-1}\in Dy$ and the conjugates of $y$ by $D$ exhaust $Dy$ by counting.

The action of $H$ on $D$ is faithful, since a kernel element would be central in $DH$. Every nonidentity element of $H$ therefore acts without nonzero fixed vectors by the same argument. A nonidentity element of $D$ has centralizer $D$. Every element outside $D$ is conjugate by $D$ to an element of $H$ by the counting argument, and its centralizer is conjugate to $H$.
\end{proof}

The remaining estimate follows just from the size of the center of a centralizer.

\begin{thm}\label{odd}
If a finite homogeneous modular solution group has a nonabelian solvable quotient, its order is divisible by $p^5$ for some prime $p$. The least odd order of a nonabelian finite homogeneous modular solution group is $243$.
\end{thm}
\begin{proof}
Choose a nonabelian solvable quotient $Q$ of least order. The obstruction recalled above and Lemma~\ref{just} make $Q$ a $p$-group. If $|Q|\leq p^4$ and $x$ is noncentral, put $C=C_Q(x)$. We have
\[
 |C|\leq p^3,\qquad |Z(C)|\geq|\langle Z(Q),x\rangle|\geq p^2.
\]
Thus $C/Z(C)$ is cyclic, so $C$ is abelian. This again contradicts the obstruction. Hence $p^5$ divides $|Q|$ and therefore also the original order.

Groups of odd order are solvable by Feit and Thompson \cite{ft}, giving the lower bound $3^5$. Equality follows from the extraspecial group of McCarthy \cite[Proposition 9.3]{jp} at $p=3$. We recall the presentation below.
\end{proof}

The Frucht theorem of \cite{jp} gives the same minimum for full graph realizations. We recover the minimum 32 of \cite[Theorem 7.2]{jp} as well. A nonsolvable group has order at least 60, and the solvable bound $2^5$ is attained below.

In fact, if $G^+(X)$ is finite of odd dimension and contains a nonclassical group dual, its dimension is divisible by $p^5$ for some odd prime $p$. Enlarge the subgroup to a block Fourier torus, apply Proposition~\ref{jpall} and Theorem~\ref{odd}, and use the divisibility theorem of Nichols and Zoeller \cite{nz} on the dual Hopf algebras.

\section{An example on 20 vertices}

We use the 5 equations of McCarthy \cite[Proposition 9.3]{jp} over $\mathbb F_p$, namely
\[
 a+c=u,\qquad b+d=v,\qquad a+d=r,\qquad b+c=s,\qquad u+v=w.
\]
We use the same presentation also at $p=2$. In the solution group, after eliminating the 5 right hand sides, the relations are
\[
 a^p=b^p=c^p=d^p=1,\quad
 [\langle a,b\rangle,\langle c,d\rangle]=1,\quad [ac,bd]=1.
\]
With $[a,b]=aba^{-1}b^{-1}$, the last relation gives $z=[a,b]=[c,d]^{-1}$. This belongs to both commuting factors and hence is central, with $z^p=1$. The order is at most $p^5$ by collection. Equality follows by using the 4 coordinate vectors at height zero in the group
\[
 (x,t)(y,s)=(x+y,t+s+x_1y_2-x_3y_4)
 \qquad (x,y\in\mathbb F_p^4,\ t,s\in\mathbb F_p).
\]
The commutator form is nonsingular on $\mathbb F_p^4$, so the center and the derived group both have order $p$. At $p=2$ this is the central product of 2 dihedral groups of order 8, the plus type group $E$.

We realize $E$ on an ordinary graph using only the 5 local planes
\[
 A=(a,c),\quad B=(b,d),\quad C=(a,d),\quad D=(b,c),\quad L=(ac,bd).
\]
Here a pair denotes the ordered basis of an elementary abelian group of order 4. On each plane take the 4 characters, numbered by their values $((-1)^x,(-1)^y)$ on the basis. Between planes use the table of common elements below.
\[
\begin{array}{c|ccc}
 &C&D&L\\ \hline
 A&a&c&ac\\
 B&d&b&bd
\end{array}
\]
Join 2 characters across one of the indicated pairs when they agree on the displayed element. There are no other edges between planes. Within each plane join points whose difference belongs to the corresponding set below.
\[
\begin{array}{c|ccccc}
 & A&B&C&D&L\\ \hline
 &\{10\}&\{10,01\}&\varnothing&\{10\}&\{10,01\}
\end{array}
\]
Here $10,01$ stand for the 2 standard vectors. Denote the resulting graph by $X$.

\begin{thm}\label{twenty}
The graph $X$ is connected, with $20$ vertices and $60$ edges. We have
\[
 G(X)=G_{cyc}(X)=\mathbb Z_2^4,\qquad G^+(X)=\widehat E
\]
up to the indicated identifications. The classical and quantum fixed spaces agree through tensor degree $2$ and differ in degree $3$.
\end{thm}
\begin{proof}
The degrees on $A,B,C,D,L$ are $7,8,4,5,6$. This counts the edges and distinguishes the 5 blocks for any quantum symmetry. The block $B$ is connected, and so is $L$. Every vertex of $C,D,L$ has a neighbor in $B$, and every vertex of $A$ has a neighbor in $L$.

For a common element $h$ write $f_h(\chi)=\chi(h)$ on either block. With the block indices understood, the rectangular adjacency matrix has the form
\[
 \frac12(11^t+f_h f_h^t).
\]
Consequently the 2 lines of $f_h$ are invariant with the same weight. Indeed the matrix times its transpose has range spanned by $1,f_h$, and the constant is fixed. Each block has at least 2 independent such characters. Multiplication recovers the third, so the entire action is diagonal in the 5 Fourier bases. The weights on each block commute, and the table gives exactly the 5-plane presentation above. Conversely the grading defined by this presentation preserves all the rectangular blocks, and the internal Cayley matrices are already diagonal in the same bases. Thus the group is $\widehat E$. Abelianization gives the classical group, and finiteness gives the assertion about $G_{cyc}$.

The 5 planes in the abelianization have precisely the intersections displayed in the table, with all other pairwise intersections trivial. Indeed $A,B$ are complementary, as are $C,D$, and a vector of $L$ has the form $(x,y,x,y)$ in the order $a,b,c,d$. The weights therefore have the same equalities before and after abelianization. This gives the same fixed spaces in degrees 1 and 2, since all weights are involutions. In degree 3 take the characters with weights $ad$ on $C$, $bc$ on $D$ and $(ac)(bd)$ on $L$, in this order. Their product in $E$ is
\[
 (ad)(bc)(ac)(bd)=z\ne1.
\]
The tensor is fixed classically since $z$ dies in the abelianization.

In fact the dimensions in degree 3 are $704$ and $698$, respectively for the classical and quantum groups. In the abelianization the 9 nonzero weights form a $3$ by $3$ square, with rows
\[
 (a,c,ac),\qquad (d,b,bd),\qquad (ad,bc,(ac)(bd)).
\]
The only triples of distinct weights with sum zero are the rows and columns, by inspection. The first 2 rows have multiplicities $2,2,2$ and the last row has multiplicities $1,1,1$. Counting also the triples containing the trivial weight gives
\[
 5^3+3\cdot5(6\cdot 2^2+3)+6(2\cdot8+3\cdot4+1)=704.
\]
Only the last row is lost in $E$. Its 3 entries commute since the product of the first 2 is $z$ times the third, an involution. Hence precisely the 6 orderings of that row disappear.
\end{proof}

Thus even agreement on ordered pairs does not suffice for cyclic Fourier liberation. The nonclassical part here is already detected by one balanced representation of the smallest possible size. Put
\[
 P=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Q=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]

\begin{prop}\label{smallmodel}
The action of $\widehat E$ on $X$ admits an inner faithful balanced representation of size $4$. Its universal model at height $1$ is stationary.
\end{prop}
\begin{proof}
Use
\[
 a=P\otimes1,\qquad b=Q\otimes1,\qquad
 c=1\otimes P,\qquad d=1\otimes Q.
\]
Here $z=-1$. The 16 ordered products $a^i b^j c^k d^l$, with binary exponents, form an orthogonal matrix basis. This proves faithfulness on the group and irreducibility. Every nonidentity element of the 5 planes has trace zero, so each plane acts by its regular representation. Fourier transformation gives rank 1 on every nonzero coordinate.

For the other half of the Haar state take the sum of the 4 characters with sign exponents
\[
 (a,b,c,d)\ \longrightarrow\ (x,x,y,x+y),\qquad x,y\in\mathbb F_2.
\]
The 2 exponents on each plane run through all pairs once. This point is balanced and remains so after translating the 4 characters by any character of $E$. Average uniformly over these translates. This gives the uniform average over the 16 characters. The irreducible of dimension 4 and these 16 characters exhaust the irreducibles by the sum of squares. Giving half the mass to the matrix point and half to the character average gives the normalized regular trace, as claimed.
\end{proof}

\section{A graph with only classical tori}

We use the magic square in the form of the 2 systems considered by Roberson and Schmidt \cite{rs}. Their local assignments allow us to describe the graph without using colors. All variables take values in $\{1,-1\}$. In square $s=0,1$, take 3 rows and 3 columns of length 3, with products prescribed by
\[
\begin{array}{c|ccc|c}
 &1&2&3&\\ \hline
 1& a&b&ab&1\\
 2& c&d&cd&1\\
 3& ac&bd& * &1\\ \hline
 &1&1&(-1)^s&
\end{array}
\]
The letters indicate how the entries would be recovered from the upper left square. We take local assignments on each line separately, whether or not a simultaneous assignment exists. There are 4 assignments for each line.

Make 2 sheets, each with a vertex $f_s$ and the 6 sets $R_i^s,C_j^s$ of local row and column assignments. Join the 2 vertices $f_0,f_1$ and join each to all 24 assignments on its own sheet. Join a row to a column on that sheet when the assignments agree in their common position. We specify the remaining edges as follows.

\begin{enumerate}
\item Make each $R_2^s,C_2^s$ a clique. Make $R_3^0\cup R_3^1$ a clique. Put all edges between $C_3^0$ and $C_3^1$.
\item Put $S_s=R_1^s\cup R_2^s$. For every $(x,y)\in S_0\times S_1$ add a new vertex adjacent just to $x,y$.
\end{enumerate}

Call this graph $Y$. The 64 vertices in the last step will force the 2 actions to commute. For the relation between quantum isomorphisms and quantum orbits on a disjoint union see also Lupini, Man\v cinska and Roberson \cite{lmr}.

\begin{lem}\label{corners}
The graph $Y$ is connected with $114$ vertices and $389$ edges. In $C(G^+(Y))$ the action on the pair $f_0,f_1$ has matrix
\[
 \begin{pmatrix}e&1-e\\1-e&e\end{pmatrix}
\]
with $e$ central. In either summand, fixing or exchanging the sheets, the new vertices impose precisely commutation between the entries of the $2$ actions on $S_0,S_1$.
\end{lem}
\begin{proof}
Connectivity follows from the edges at $f_0,f_1$ and the definition of the new vertices. The degrees, with the 2 sheets combined, are
\[
\begin{array}{c|rrrrrrrr}
 &f&R_1&R_2&R_3&C_1&C_2&C_3&S_0\times S_1\\ \hline
 \text{size}&2&8&8&8&8&8&8&64\\
 \text{degree}&25&15&18&14&7&10&11&2 .
\end{array}
\]
This gives the edge count and makes every displayed class invariant. Incidence with the pair $f_0,f_1$ pulls each sheet indicator back to the corresponding indicator on each class of assignments. Thus the coefficients preserving the sheet are supported on $e$, and the others on $1-e$. All these coefficients commute with $e$.

On the set of new vertices let $p_x$ be the indicator of the neighbors of $x\in S_0\cup S_1$. With $\alpha$ the coaction, incidence says
\[
 \alpha(p_x)=\sum_{x'\in S_0\cup S_1}p_{x'}\otimes u_{x'x}.
\]
The products $p_xp_y$ for $x\in S_0,y\in S_1$ are all the point masses. Hence the remaining entries are generated by the preceding ones and $e$ is central. On either summand, evaluating $\alpha(p_x)\alpha(p_y)=\alpha(p_y)\alpha(p_x)$ at a new vertex gives the commutation of the 2 corresponding coefficients, since the target sheets are prescribed and distinct. All choices of the 2 coefficients occur. Conversely commuting actions on the 2 sets give the product magic matrix, reversing the output order in the exchange case. It intertwines incidence by summing over either coordinate. Transposed incidences follow by unitarity, and the clique and complete bipartite edges are preserved under either choice of sheets.
\end{proof}

For the next computation let $\mathcal A_\epsilon$ be the universal algebra of a square of self-adjoint involutions, commuting on each line, with all line products $1$ except the last column product $\epsilon\in\{1,-1\}$. We recall the calculation in order to keep track of the 2 directions of an exchange.

\begin{lem}\label{magic}
The algebra for a magic map from the assignments on sheet $s$ to those on sheet $t$, preserving line labels and row-column incidence, is $\mathcal A_{(-1)^{s+t}}$. We have
\[
 \mathcal A_1=C(\mathbb Z_2^4),\qquad \mathcal A_{-1}=M_4(\mathbb C)
\]
with the upper left $2$ by $2$ entries generating either algebra.
\end{lem}
\begin{proof}
On the 4 assignments of a line, the constant and the 3 coordinate signs form an orthogonal basis. The incidence between row $i$ and column $j$ is half the sum of the constant matrix and the outer product of the 2 signs at $ij$. Intertwining it and its transpose sends the source sign to the target sign times a common coefficient $U_{ij}$ on the 2 lines, by the rank one argument of Section 5. These coefficients are self-adjoint involutions. Multiplication on a line makes them commute and gives the ratio of the 2 prescribed products.

Conversely, for source assignment $x$ and target assignment $y$ on a given line the formula
\[
 W(y,x)=\prod_{k=1}^3\frac{1+y_k x_k U_k}{2}
\]
uses the 3 entries on that line. The third projection is redundant by the sign product. The joint projections are magic by the spectral decomposition on the first 2 signs, and they intertwine all incidences by their sign equations. These constructions are inverse.

Denote the first 2 rows by $(a,b,ab),(c,d,cd)$. The last row has to be $(ac,bd,acbd)$, with $acbd=\epsilon abcd$. Cancellation gives $cb=\epsilon bc$. Using also $bdac=\epsilon abcd$ and the initial row and column commutations gives $da=\epsilon ad$. Conversely these 2 relations and the commutations of $a,b$ with one another, $c,d$ with one another, $a,c$ and $b,d$ imply all the square equations. For $\epsilon=1$ the 4 signs are independent. For $\epsilon=-1$ we have 2 pairs of anticommuting involutions, commuting across pairs, realized by
\[
 a=P\otimes1,\qquad d=Q\otimes1,\qquad b=1\otimes P,\qquad c=1\otimes Q.
\]
They generate $M_4(\mathbb C)$, and collecting words gives the matching dimension bound 16.
\end{proof}

The distinction between 2 matrix factors and 2 free copies of the matrix algebra is decisive here. The first 2 rows generate the whole algebra in each direction, so imposing the commutations of Lemma~\ref{corners} suffices.

\begin{thm}\label{big}
For $H=G^+(Y)$ we have
\[
 C(H)=C(\mathbb Z_2^8)\oplus M_{16}(\mathbb C),\qquad
 H_{tor}=G(Y)\simeq\mathbb Z_2^8 .
\]
Every proper quantum subgroup of $H$ is classical.
\end{thm}
\begin{proof}
On $e$ the 2 maps are from each sheet to itself. On $1-e$ they go from each sheet to the other. Lemmas~\ref{corners} and \ref{magic}, including their converses, give
\[
 eC(H)=\mathcal A_1\otimes\mathcal A_1,\qquad
 (1-e)C(H)=\mathcal A_{-1}\otimes\mathcal A_{-1}.
\]
All tensor products here are finite dimensional. The characters are precisely the independent translations by homogeneous squares on the 2 sheets, giving the group $K=\mathbb Z_2^8$.

Let $\pi$ denote projection onto the matrix summand. Any quantum subgroup whose quotient map does not kill $1-e$ retains this entire simple summand. Its quotient map therefore admits $\pi$ as a factor, and also admits $(\pi\otimes\pi)\Delta$ as a factor by the coproduct equation. On the pair of vertices $\Delta(e)=e\otimes e+(1-e)\otimes(1-e)$, so the latter representation is supported on $e$.

Write $U^s_{ij}$ for the matrix of the sign at position $ij$ in the map from sheet $s$ to the opposite sheet. The superscripts $0,1$ use the first and second tensor factors of $M_4\otimes M_4$, respectively. For the sign of a translation on sheet $s$ let $t^s_{ij}$ be its coordinate function on $K$, extended by zero to the other summand. Composition of the 2 sign equations gives
\[
 (\pi\otimes\pi)\Delta(t^s_{ij})=U^{1-s}_{ij}\otimes U^s_{ij}.
\]
Indeed applying the rightmost magic matrix first sends the sign on $s$ to the one on $1-s$, and the leftmost sends it back.

Take the 4 upper left positions on both sheets. The products of the resulting 8 matrices, each used with exponent 0 or 1 in fixed order, are linearly independent. Their first tensor legs alone are the 256 distinct ordered Pauli products on 4 qubits, up to signs, and the second legs are invertible. Hence $(\pi\otimes\pi)\Delta$ is faithful on the 256-dimensional summand $C(K)$. The subgroup must retain both summands and is $H$.

Finally the displayed coproduct at $ij=11$ is not invariant under the flip, since $U^0_{11}$ and $U^1_{11}$ are linearly independent. Thus $H$ itself is not a group dual. Every group dual subgroup is consequently classical, and the cyclic subgroups of $K$ generate $K$.
\end{proof}

In particular the representation $\pi$ alone is inner faithful. It has no classical summand.

There is a useful comparison with the Kac--Paljutkin quantum group $KP$ \cite{kp}. Its group dual subgroups have order at most 4, by divisibility and noncocommutativity, so they too are classical. But $KP$ cannot occur as the full quantum automorphism group of an ordinary graph, by \cite[Theorem 7.12]{frucht}. For background on finite Hopf algebras and their permutation actions see Andruskiewitsch \cite{andru} and \cite{bbn}.

Both function algebras have the form $\mathbb C^{n^2}\oplus M_n(\mathbb C)$, with $n=2,16$ respectively. Their simple modules are the characters $g\in A$ and one module $m$ of dimension $n$, with $A=\mathbb Z_2^2$ for $KP$ and $A=K$ for $H$. Tensoring via the coproduct gives
\[
 g\otimes m\simeq m\otimes g\simeq m,\qquad
 m^*\simeq m,\qquad m\otimes m\simeq\bigoplus_{g\in A}g .
\]
Indeed the first 2 formulas follow by uniqueness of $m$. By duality each $g$ occurs once in $m\otimes m$, and $|A|=n^2$ gives the dimension. These are the fusion rules of Tambara and Yamagami \cite{ty}, with fiber functors classified by Tambara \cite{tambara}. The point of Theorem~\ref{big} is the realization of such a quantum group as the full quantum automorphism group of a graph.

In the terminology of \cite{toral} we can restore toral generation for $H$ by twisting. We can even do this on the graph, by changing the last column product on sheet 1 to $+1$. Denote the resulting graph by $Y_0$. For the general relation between quantum isomorphisms and subgroups of classical automorphism groups see Musto, Reutter and Verdon \cite{mrv}.

Put $Y_1=Y$ and let $d_b$ be the adjacency matrix of $Y_b$. Write $C(Iso(Y_b,Y_c))$ for the universal $C^*$-algebra generated by a magic matrix $w$ satisfying $d_cw=wd_b$, with columns indexed by the source and rows by the target.

\begin{prop}\label{squareiso}
For the graph $Y_0$ we have
\[
 G^+(Y_0)=G(Y_0)=(\mathbb Z_2^4\times\mathbb Z_2^4)\rtimes\mathbb Z_2,
\]
with the last factor exchanging the first $2$ factors. We have
\[
 C(Iso(Y_0,Y))\simeq
 (\mathbb C^{16}\otimes M_4(\mathbb C))\oplus
 (M_4(\mathbb C)\otimes\mathbb C^{16}).
\]
In particular $Y_0$ and $Y$ are quantum isomorphic, and a magic matrix implementing the isomorphism over $M_n(\mathbb C)$ exists precisely for $4\mid n$.
\end{prop}
\begin{proof}
We compute all 4 algebras at once. The change of sign leaves the degree table of Lemma~\ref{corners} unchanged. Since $w$ sends the source degree vector to the target degree vector, a coefficient between different classes of the table vanishes. Indeed we can multiply the degree equation by this coefficient, using row orthogonality.

The projections $e_j=w_{f_j,f_0}$, $j=0,1$, sum to 1. Incidence with the distinguished pair forces every coefficient from sheet $s$ to sheet $s+j$ to be supported on $e_j$, with indices modulo~2. On the new vertices the products of the incidence functions are still the point masses, both at the source and at the target. Thus exactly as in Lemma~\ref{corners}, the $e_j$ are central. In the summand $e_j$ the new vertices impose commutation between the 2 maps on the first 2 rows and their own matrix is determined by these maps.

The last column products on the source and target sheets are $(-1)^{bs}$ and $(-1)^{c(s+j)}$. By Lemma~\ref{magic} only their ratio enters, and the first 2 rows generate the algebra of the entire sheet map. We obtain
\[
 C(Iso(Y_b,Y_c))\simeq
 \bigoplus_{j=0,1}\ \bigotimes_{s=0,1}\mathcal A_{(-1)^{bs+c(s+j)}} .
\]
Indeed in each summand the 2 universal square maps give the desired magic matrix on the assignments. On the new vertices we use their product in the order of the target sheets, reversing the order for $j=1$. The inverse map recovers the 2 squares by taking the coefficients of the coordinate signs. This also shows that no extra relations occur between the factors.

For $b=c=0$ every factor is commutative. The transformations are independent translations on the 2 sheets, followed by the identity or the exchange. This gives the stated group. For $b=0,c=1$ the negative sign occurs at $s=1$ for $j=0$ and at $s=0$ for $j=1$. This gives the second formula, with 32 simple summands, all of size 4.

For instance, take $j=0$, the identity on sheet 0 and the Pauli solution of Lemma~\ref{magic} on sheet 1. This gives an isomorphism in size 4. We obtain the other irreducible solutions, up to unitary equivalence, by allowing any translation on sheet 0 and precomposing also with the exchange on $Y_0$. Every finite dimensional solution is a direct sum of these, proving the divisibility assertion.
\end{proof}

Put $F=G(Y_0)=K\rtimes\langle\tau\rangle$, with $\tau$ the exchange of the 2 factors of $K=\mathbb Z_2^4\times\mathbb Z_2^4$. In particular
\[
 \dim C(Iso(Y_0,Y))=32\cdot 16=512=|F|.
\]
By the results of Brannan, Chirvasitu, Eifler, Harris, Paulsen, Su and Wasilewski \cite{bigalois}, this isomorphism algebra is a bi-Galois object for $C(F)$ and $C(H)$. Thus $F$ and $H$ are monoidally equivalent.

We next identify the twist, including the involution. For comparison, the deformation giving $KP$ in Enock and Vainerman \cite[Section 6.4]{ev} uses a pseudo-$2$-cocycle with nontrivial coboundary. Here we have a $2$-cocycle. Write $\tau$ also for the exchange on $\widehat K$, and label a character on one sheet by its exponents at $a,b,c,d$, in this order.

\begin{prop}\label{untwist}
The quantum group $G^+(Y)$ is the unitary dual $2$-cocycle twist of $F=G(Y_0)$ given by the bicharacter
\[
 \Omega(x,y)=(-1)^{x_{1,d}y_{1,a}+x_{1,c}y_{1,b}}
\]
on $\widehat K$, where $x=(x_0,x_1)$ and $y=(y_0,y_1)$.
\end{prop}
\begin{proof}
In $C(F)$ use the character basis on the 2 cosets,
\[
 f_x^i(\tau^j k)=\delta_{ij}\chi_x(k),\qquad
 \Delta(f_x^i)=\sum_{l+j=i}f_{\tau^j x}^l\otimes f_x^j .
\]
Indeed $(\tau^l h)(\tau^j k)=\tau^{l+j}\tau^j(h)k$. The coproduct of $C(F)$ will stay unchanged throughout.

Let $p_x$ be the minimal projections of $\mathbb C[K]$ and put
\[
 p_x=\frac1{|K|}\sum_{k\in K}\overline{\chi_x(k)}\,k,\qquad
 J=\sum_{x,y}\Omega(x,y)p_x\otimes p_y.
\]
We have $\widehat\Delta(p_x)=\sum_{y+z=x}p_y\otimes p_z$ for the ordinary group algebra coproduct. Thus unitarity and the cocycle identity for $J$ follow from the modulus and bicharacter identities for $\Omega$. We use the coproduct $J\widehat\Delta(\,\cdot\,)J^*$ on $\mathbb C[F]$, with its original multiplication and involution.

Dually we obtain the product of Doi and Takeuchi \cite{dt}. In fact for $h=\tau^j k$ we have
\[
 f_x^i(p_a h p_b)=\delta_{a,\tau^i x}\delta_{b,x}f_x^i(h),
\]
by moving the first projection past $\tau^j$ and evaluating the character. Pairing with $J(h\otimes h)J^*$ now gives
\[
 \begin{split}
 f_x^i\star f_y^j&=\delta_{ij}\kappa_i(x,y)f_{x+y}^i,\\
 \kappa_i(x,y)&=\Omega(\tau^i x,\tau^i y)\overline{\Omega(x,y)}.
 \end{split}
\]
In particular the elements $f_0^i$ are the units of the 2 summands.

Write $\dagger$ for the new adjoint. The unitary representations of $F$ still give unitary corepresentations, since the dual algebra $\mathbb C[F]$ has kept its multiplication and involution. Indeed, for such a representation $V=(v_{ij})$ and the twisted antipode $S_J$ on $\mathbb C[F]$, duality gives
\[
 v_{ij}^\dagger(h)=\overline{v_{ij}(S_J(h)^*)}=v_{ji}(S_J(h)).
\]
Thus the adjoint matrix is the inverse by the antipode equations. Apply this first to the character $f_0^0-f_0^1$. Its square is 1, so it is self-adjoint, and the 2 units $f_0^i$ are self-adjoint as well. Next use the representation
\[
 V_x=\begin{pmatrix}
 f_x^0&f_{\tau x}^1\\ f_x^1&f_{\tau x}^0
 \end{pmatrix}.
\]
On $K$ this is diagonal with entries $\chi_x,\chi_{\tau x}$, and $\tau$ exchanges the 2 basis vectors. Unitarity of the first column, multiplied by $f_0^i$, gives
\[
 (f_x^i)^\dagger\star f_x^i=f_0^i.
\]
On the other hand $f_x^i\star f_x^i=\kappa_i(x,x)f_0^i$. Since $\kappa_i(x,x)$ is a sign, we obtain
\[
 (f_x^i)^\dagger=
 \Omega(\tau^i x,\tau^i x)\overline{\Omega(x,x)}\,f_x^i .
\]

Map $f_x^0$ to the corresponding character on $e$ and $f_x^1$ to the ordered product of the 8 signs $U^s_{ij}$ of Theorem~\ref{big} with exponents $x$. We use the order $a,b,c,d$ on sheet 0 followed by the same order on sheet 1. For $i=0$ the product sign is 1. For $i=1$ it counts exactly the interchanges of $d$ with $a$ and $c$ with $b$ on both sheets. Reversing an ordered product gives the same sign at $y=x$. The character and Pauli bases therefore give a $*$-algebra isomorphism.

Finally at any one of the 4 positions, suppressing the indices $ij$, composition of the sign maps gives
\[
 \begin{split}
 \Delta(t^s)&=t^s\otimes t^s+U^{1-s}\otimes U^s,\\
 \Delta(U^s)&=U^s\otimes t^s+t^{1-s}\otimes U^s .
 \end{split}
\]
Here the right factor acts first. For example, to go from $s$ to $1-s$ we can exchange on the second step or on the first one. These are precisely the 2 terms of the second formula. In multiplying these formulas all the right factors must use the same summand, and likewise on the left. An exchange interchanges the 2 whole lists in the left factor, preserving their internal orders. Since the lists commute with each other, we get the stated coproduct of $f_x^i$ for every $x$.
\end{proof}

\section{Balanced models and further examples}

We first compute the model of smallest height for $Y$. The 2 summands in Theorem~\ref{big} will contribute equally, both to the model dimension and to the Haar state.

\begin{thm}\label{largeheight}
The quantum orbit sizes on $Y$ are
\[
 2,\quad 8,8,8,8,8,8,\quad 16,16,32 .
\]
Every balanced representation of $C(G^+(Y))$ is inner faithful. There is a stationary model of height $1$, in dimension $32$.
\end{thm}
\begin{proof}
The translations on a sheet are parametrized by the 4 independent bits of the upper left square. They are transitive on each set of 4 assignments, since the first 2 entries of each line are independent linear functions of these bits. The 2 sheets translate independently. Thus for each $i,j\in\{1,2\}$ the 16 new vertices in $R_i^0\times R_j^1$ form a classical orbit.

Under the exchange, a line maps to the same line on the other sheet. Each coefficient there is a projection of rank 4 in dimension 16. Indeed in its own $M_4$ factor the 2 independent signs give rank 1, since both and their product are traceless Pauli products. On the new vertices the exchange takes $(i,j)$ to $(j,i)$ and the coefficients have rank 1 by the product formula. This proves the orbit list, including the 2 separate diagonal classes and the common off-diagonal class. In particular the least common multiple is 32. Balance on the pair $f_0,f_1$ forces half the dimension on $1-e$, and Theorem~\ref{big} gives inner faithfulness.

For a point at height 1 take $\pi$ together with 16 classical translations. On each sheet use the 4 upper left bit squares
\[
 \begin{pmatrix}x&y\\y&x+y\end{pmatrix},
 \qquad x,y\in\mathbb F_2,
\]
and take all pairs of these choices on the 2 sheets. On either rows or columns the first 2 bits are $(x,y),(y,x+y),(x+y,x)$ respectively. Each pair is uniformly distributed. Thus on each assignment class the classical summand has rank 4 per allowed entry, and on each product class rank 1. Adding $\pi$ gives rank 16 on the distinguished pair, rank 4 on the classes of size 8, rank 2 on each diagonal product class and rank 1 on the off-diagonal class. These are precisely the required ranks.

Translate the 16 classical choices by a uniformly random element of $K$, leaving $\pi$ unchanged. Each point stays balanced. The average trace is
\[
 \frac12\left(\frac1{256}\sum_{k\in K}ev_k\right)
       +\frac12 tr_{16}\circ\pi .
\]
This is the normalized regular trace, hence Haar. One can also see it directly. Haar invariance on the distinguished pair gives mass $1/2$ to each summand, classical translations give the uniform measure on $K$, and traciality gives the normalized trace on the matrix summand.
\end{proof}

The accompanying script \texttt{check.py} constructs the 3 edge lists, checks the magic and adjacency equations by integer arithmetic, and verifies the ranks in Proposition~\ref{smallmodel} and Theorem~\ref{largeheight}. It checks the ordered pair supports on $X$ and the 256 independent matrices and nonsymmetric tensor used in Theorem~\ref{big} on $Y$. It checks the 32 irreducible quantum isomorphisms in Proposition~\ref{squareiso}, and the product, adjoint and coproduct formulas in Proposition~\ref{untwist}.

There is also a question suggested by the 2 finite examples. On $X$ the full group is a torus, and the obstruction concerns the cyclic bases. On $Y$ even the full family of tori fails, but the vertex orbits already detect the failure. By Theorem~\ref{abel} the classical group in the next question would have to be nonabelian.

\begin{question}
Can a finite simple graph with identical classical and quantum orbitals satisfy $G^+(X)_{tor}\ne G^+(X)$? Can this happen for a vertex-transitive graph?
\end{question}

\section{Free wreath products, 3 copies}

We now turn to the positive side of the liberation question. In the tree recursion a rooted branch can occur several times at a vertex. Write $L$ for its rooted quantum group, with magic matrix $u$. For $r$ copies the group which occurs is the free wreath product of Bichon \cite{wreath}
\[
 W_r=L\wr_* S_r^+,\qquad w_{ia,jb}=u^{(i)}_{ab}v_{ij}.
\]
Here $v$ is the outer magic matrix of $S_r^+$ and we have $r$ copies of $C(L)$, with the relations that copy $i$ commutes with row $i$ of $v$. We can take for $L$ any quantum permutation group. For the extension to quantum automorphism groups of finite dimensional algebras see Fima and Pittau \cite{fp}. Write $L\mathbin{\widehat *}M$ for the compact quantum group whose coordinate algebra is the unital free product. We will use the description of its irreducibles by Wang \cite{wangfree}, as alternating words of nontrivial irreducibles of the factors.

For $r\geq5$ we have $W_r=\langle S_r^+,L^{(1)}\rangle$ by \cite{models}, with $L^{(1)}$ acting on the first copy alone. For $r=3$ this formula fails as soon as $L\ne1$. Indeed the relations making the entries of $v$ central hold on both subgroups, and define a quantum subgroup, as is seen by applying the coproduct. On the other hand, we have the following subgroups of $W_3$,
\[
 K_i=L^{(i)}\mathbin{\widehat *}S_{\{1,2,3\}-\{i\}},\qquad i=1,2,3.
\]
We let $L$ act on copy $i$ and exchange the other 2 copies independently. For $L\ne1$ the nonconstant outer coefficients here do not commute with the first factor. For $L=\mathbb Z_2$ this amounts to flipping one edge of a matching and exchanging the other 2 edges.

Our aim is to prove that these 3 subgroups suffice. For a unitary corepresentation $\alpha$ of $L$ we use the corepresentation
\[
 a(\alpha)_{ix,jy}=\alpha^{(i)}_{xy}v_{ij}
\]
of $W_3$, so that $a(1)=v$ and $a(u)=w$. Indeed the formula
\[
 \Delta(\alpha^{(i)}_{xy})=\sum_{j,z}\alpha^{(i)}_{xz}v_{ij}\otimes\alpha^{(j)}_{zy}
\]
holds first for $u$ and extends to all coefficients by the row relations. Multiplying by $\Delta(v_{ij})$ gives the corepresentation equation. Let $\epsilon$ be the sign of the outer $S_3=S_3^+$. In tensor products we often omit the tensor product signs.

Choose lists of nontrivial irreducibles $\alpha_{t1},\ldots,\alpha_{tm_t}$ of $L$, with $1\leq t\leq n$ and $m_t\geq1$. In the product
\[
 a(\alpha_{t1})\,\epsilon\,a(\alpha_{t2})\,\epsilon\cdots\epsilon\,a(\alpha_{tm_t})
\]
keep the same outer index, called the color, throughout. For a one-term list this just means $a(\alpha_{t1})$. Call this a run, and denote the tensor product of its inner spaces by $E_t$, of dimension $d_t$. Take the product of the $n$ runs, requiring consecutive runs to have distinct colors. We obtain a space $V$ with a copy of $E_1\otimes\cdots\otimes E_n$ at each path
\[
 c=(c_1,\ldots,c_n),\qquad c_t\in\{1,2,3\},\qquad c_t\ne c_{t+1}.
\]
Write $V_a$ for the part with $c_1=a$. The space $V$ is invariant under $W_3$. Indeed the part of a coefficient at 2 consecutive inner letters, with the inner indices omitted, can be written
\[
 \alpha^{(i)}v_{ij}\epsilon^\delta v_{kl}\beta^{(k)},\qquad \delta=0,1.
\]
We have used just the commutation of $\beta^{(k)}$ with its own row. The 2 outer projections and $\epsilon$ belong to $C(S_3)$ and commute. The product vanishes when exactly one of $i=k$ and $j=l$ holds, by row and column orthogonality. Thus equality of consecutive colors is preserved at every gap.

\begin{lem}\label{pathreduce}
Every tensor power of $w$ embeds into a direct sum of outer corepresentations and spaces $V$ as above, possibly tensored on the left and right by the sign.
\end{lem}
\begin{proof}
Decompose $u$ into irreducibles. For a nontrivial $\alpha$ we have
\[
 v\,a(\alpha)\simeq 2a(\alpha)\oplus\epsilon\,a(\alpha).
\]
Indeed, for each color of the second factor take the equal color of the first factor, then the sum and the difference of the other 2 colors. Orient the difference by the cyclic order on the 3 colors. More explicitly, above the second color $j$ the vectors in the first factor are
\[
 e_j,\qquad \frac{e_{j+1}+e_{j-1}}{\sqrt2},\qquad
 \frac{e_{j+1}-e_{j-1}}{\sqrt2}
\]
with indices taken cyclically. A permutation sending $j$ to $i$ takes this basis to the corresponding basis at $i$, multiplying the last vector by its sign. This computes the outer coefficients because we can put the 2 entries of $v$ to the left of the inner coefficient. The same computation works on the right, with the sign on the right. Since $v$ commutes with $\epsilon$, this removes all $v$'s whenever an inner letter is present.

Cancel adjacent signs and split according to equality or inequality at every neighboring pair of colors. All these projections are diagonal and commute. If an equal pair has no intervening sign, its product on that part is $a(\alpha\otimes\beta)$. Decomposing and starting again decreases the number of inner letters. More precisely, induct on the number of inner letters. Test the unsigned gaps one at a time, continuing each time on the unequal part. The equal part, with any earlier tests, is a subrepresentation of the whole fused word. Thus we can forget the earlier tests on that part and use the embedding supplied by induction.

On unequal colors we can remove an intervening sign. Put $D(i,k)$ equal to the sign of the permutation with first 2 values $i,k$. For $i\ne k$ and $j\ne l$ we have
\[
 \epsilon v_{ij}v_{kl}=D(i,k)D(j,l)v_{ij}v_{kl}.
\]
In fact $j\to i,l\to k$ prescribe the whole permutation. Thus diagonal conjugation by $D$ on these 2 colors removes the sign. These conjugations commute even at gaps with a common endpoint. We are left with a sign at every equal pair and no sign at the unequal pairs, as required.
\end{proof}

We study the restriction to $K_i$. Write $q$ for the sign of its second factor and $p=(1+q)/2$. A run of color $i$ carries the irreducible word
\[
 R_t=\alpha_{t1}q\alpha_{t2}q\cdots q\alpha_{tm_t}.
\]
On the other 2 colors it carries the identity on $E_t$ and the matrix
\[
 q^{m_t-1}\begin{pmatrix}p&1-p\\1-p&p\end{pmatrix}.
\]
In particular a string of colors avoiding $i$ can only stay put or be reflected by the transposition fixing $i$.

We will use only certain slices of the restriction to $K_i$. Write $A$ for its polynomial algebra and $V|_{K_i}$ for the matrix of the restriction. Put
\[
 B_i=\{(id\otimes f)(V|_{K_i})\mid f\in A^*,\
                 f(qx)=f(x)\text{ for all }x\in A\},\qquad
 B=\langle B_1,B_2,B_3\rangle ,
\]
where the dual is algebraic. To see the effect of this condition, pair up the irreducibles of $K_i$ as $\beta,q\beta$, taking for $\beta$ the words which do not start with $q$, including the empty word. In the natural bases the entries of $q\beta$ are obtained by multiplying those of $\beta$ on the left by $q$. By linear independence of matrix coefficients we can prescribe an arbitrary matrix on $\beta$, independently for each pair. The same matrix acts on $q\beta$, with identities on the multiplicity spaces in both cases. In particular $B_i$ is a unital $*$-algebra, even if only one member of some pairs occurs.

All $B_i$ preserve the initial color. For initial color $i$ this already holds for the whole restriction. For initial color $a\ne i$ the first run gives the flip matrix above. Here
\[
 f(q^{m_1-1}px)=f(x),\qquad f(q^{m_1-1}(1-p)x)=0.
\]
Thus on $V_a$ such a slice is the identity on $E_1$ times the same slice on the suffix, restricted to paths whose next color differs from $a$. The outer $S_3$ normalizes $B$, since conjugation permutes the $K_i$ and carries the sign of the second factor to the corresponding sign.

\begin{lem}\label{different}
For distinct $a,b$ the representations of $B$ on $V_a,V_b$ are inequivalent.
\end{lem}
\begin{proof}
Take $i=a$. We will separate the traces already on $B_i$. For the suffix starting at run $t$ sum the diagonal coefficients of the restriction to $K_i$ over paths starting at $i$, and multiply this sum on the left by $p$. Call the result $M_t$. Use a specified starting color different from $i$ for $N_t$. Both choices give the same answer by the outer transposition. Evaluation by arbitrary functionals on these elements gives the traces of our slices, since $x\to f(px)$ describes precisely the allowed functionals.

Put $\chi_t=Tr(R_t)$, the unnormalized character. We have
\[
 M_n=p\chi_n,\qquad N_n=d_np,\qquad
 M_t=2p\chi_t pN_{t+1},\qquad N_t=d_t(M_{t+1}+N_{t+1})\quad(t<n).
\]
Indeed the diagonal sum for a suffix starting away from $i$ already has $p$ on the left, by the flip matrix. After color $i$ there are 2 such choices. After a different color there is one choice of each kind.

We claim that $M_t,N_t$ are left linearly independent over $pAp$. We measure the length of a reduced word by the number of its irreducible letters. If $0\ne x\in pAp$, every longest word in its matrix coefficient expansion ends in $q$. Indeed $xq=x$, and right multiplication by $q$ pairs each word ending in the other factor, as well as the empty word, with the word obtained by appending $q$.

Suppose this maximal length is $l$. The word $R_t$ begins and ends in $L$. Hence multiplication by $\chi_t$ gives terms of length $l+2m_t-1$ by concatenation, all ending in $L$. These terms cannot cancel. Distinct longest words remain distinct, and on each one the new coefficient matrix is the old one tensored with the identity of $E_t$. All the shorter words give terms of strictly smaller length. Consequently
\[
 x\chi_t\notin Ap,\qquad x\chi_t p\ne0.
\]
Indeed every nonzero element of $Ap$ has all its longest words ending in $q$, and multiplying $x\chi_t$ by $p$ appends a $q$ to the longest terms with coefficient $1/2$.

At $t=n$ a relation $xM_n+yN_n=0$ would give $x\chi_n=-d_ny\in Ap$, so $x=y=0$. Now at $t<n$ the same relation gives
\[
 d_tyM_{t+1}+(2x\chi_t p+d_ty)N_{t+1}=0 .
\]
Both coefficients belong to $pAp$. Induction gives $y=0$ and $x\chi_t p=0$, hence $x=0$. In particular $M_1\ne N_1$, by taking $x=p,y=-p$. A functional separating them gives different traces on $V_a,V_b$.
\end{proof}

We next prove irreducibility. The transposition $\tau_a$ fixing $a$ will be useful here. On $K_a$ it is the classical point given by the counit on $L$ and $q=-1$.

\begin{lem}\label{paths}
The algebra $B$ acts irreducibly on each $V_a$.
\end{lem}
\begin{proof}
For one run this follows from $R_1$ and the description of $B_a$. Suppose $n>1$ and use induction on the suffix. First adjoin $\tau_a$ to $B$ on $V_a$. On an irreducible word of $K_a$ the transposition acts by the scalar $(-1)^l$, where $l$ counts the letters $q$. Thus its 2 spectral projections separate the members of each pair $\beta,q\beta$. Together with $B_a$ we now have all slices of $K_a$.

Let $P$ be an orthogonal projection commuting with this larger algebra. On $V_a$ the restriction to $K_a$ is $R_1\otimes U$, where $U$ is the suffix with starting color different from $a$. Take the normalized partial trace
\[
 T=(tr_{E_1}\otimes id)P.
\]
This is an intertwiner of $U$, by closing the first leg with the conjugate of $R_1$. Explicitly, if $C(1)=d_1^{-1/2}\sum_j\bar e_j\otimes e_j$ for an orthonormal basis of $E_1$, we have
\[
 T=(C^*\otimes I)(I\otimes P)(C\otimes I).
\]
Here $C$ intertwines $1$ and $\bar R_1 R_1$ since we are in the Kac case. For $i\ne a$ the slices of $B_i$ act on the suffix alone, so $T$ commutes with these suffix slices too. Since $T$ intertwines $U$, it also commutes with the suffix slices for $i=a$, and with $\tau_a$ on the suffix. Let $b,c$ be the other colors. The space of $U$ is the sum of the 2 suffix spaces starting at $b,c$. The restricted suffix algebra acts irreducibly on each by induction, with inequivalent representations by Lemma~\ref{different}. Thus $T$ is scalar on each of them. The transposition interchanges them, so the scalars coincide and $T=\lambda I$.

The corepresentations $U$ and $qU$ are equivalent. Indeed conjugate by the diagonal sign distinguishing the 2 possible starting colors of the suffix. On the first flip matrix this keeps $p$ and negates $1-p$, giving multiplication by $q$ on the left. Choose a longest irreducible word $\beta$ of $U$. It starts with $q$, since otherwise $q\beta$ would be longer. Hence $R_1\beta$ is reduced and has maximal length in $R_1\otimes U$. Its isotypic space is exactly
\[
 E_1\otimes U_\beta,
\]
where $U_\beta$ denotes the isotypic space of $\beta$. Indeed a summand of $U$ of smaller length cannot attain this length in the product. A word of the same length beginning in $L$ loses at least one letter by fusion, and among the words beginning in $q$ only $\beta$ gives the specified concatenation.

Write $U_\beta=H_\beta\otimes F_\beta$ with $F_\beta$ the multiplicity space. Since $P$ intertwines $R_1\otimes U$, on this isotypic space we have
\[
 P|_{E_1\otimes U_\beta}=I_{E_1}\otimes I_{H_\beta}\otimes P_\beta
\]
for a projection $P_\beta$ on $F_\beta$. Compressing the partial trace $T$ to $U_\beta$ now gives $\lambda I_{U_\beta}=I_{H_\beta}\otimes P_\beta$. Thus $\lambda=0$ or $1$. Faithfulness of the partial trace applied to $P$ or $I-P$ gives $P=0$ or $I$.

It remains to remove $\tau_a$. The word $qR_1\beta$ is absent by length, since $R_1$ begins in $L$. The slice equal to the identity on the pair $R_1\beta,qR_1\beta$ and zero on all other pairs therefore gives the projection $F$ onto $E_1\otimes U_\beta$ in $B_a$ on $V_a$. In particular $\tau_a$ is scalar on its range. If $B$ had a proper nonzero invariant space $M$, then $M$ and $\tau_a M$ would have zero intersection and span $V_a$, by normalization and the irreducibility just proved. But $FM$ lies in their intersection since $F$ preserves $M$ and $\tau_a$ is scalar on $FM$. The same holds for $F\tau_a M$, contradicting $F\ne0$.
\end{proof}

This proves the required generation result in all tensor degrees.

\begin{thm}\label{three}
For any quantum permutation group $L$ we have
\[
 L\wr_* S_3=\langle K_1,K_2,K_3\rangle.
\]
In fact one can use just $S_3$ and $K_1$.
\end{thm}
\begin{proof}
The join contains the outer transpositions. On a path space its commutant is contained in the commutant of $B$, hence is scalar on each $V_a$ by the 2 lemmas. Permuting the colors makes the 3 scalars equal. Thus the restriction is irreducible, of dimension at least 3. Tensoring on either side by the sign preserves this fact. By Lemma~\ref{pathreduce} only the outer summands can contribute fixed vectors, and on them we have the full $S_3$. Equality of fixed spaces for all powers of the magic matrix gives the assertion by Woronowicz's Tannakian duality \cite{wtk}.
\end{proof}

\section{Free wreath products, 4 copies}

At $r=4$ we will prove the generation formula with a single inner copy, as asked in \cite{models}. The proof uses the defining representation of $SU_2$. We first explain how to detect a proper subgroup of a dual free product.

\begin{lem}\label{normal}
Let $H\subset K\mathbin{\widehat *}L$ be a proper quantum subgroup, with $K,L$ of Kac type. Assume that no nontrivial irreducible of either factor has an $H$-fixed vector. Then $2$ nonempty reduced words of equal length starting in opposite factors become equivalent on $H$.
\end{lem}
\begin{proof}
Take a shortest nonempty reduced word having an $H$-fixed vector, by Woronowicz's Tannakian duality \cite{wtk} and the free product rule of Wang \cite{wangfree}. Length 1 is excluded by hypothesis. At odd length we can cyclically rotate the word by rigidity, then fuse the 2 adjacent letters of the same factor. All resulting words are shorter and still nonempty.

At length $2n$ write the word as $UV$ with halves of length $n$. The restriction of $U$ to $H$ remains irreducible. Indeed in $\bar U U$ the 2 middle letters fuse, so every nonempty reduced summand has length less than $2n$. Hence the endomorphism space is unchanged. The same holds for $V$. The fixed vector corresponds by duality to a nonzero morphism from $\bar U$ to $V$. Schur's lemma therefore gives $\bar U\simeq V$ on $H$. Their initial letters are the dual of the last letter of $U$ and the first letter of $V$, so they belong to opposite factors.
\end{proof}

For instance, if every nontrivial irreducible of $K$ has a nontrivial constituent on $K_0\subset K$, then
\[
 K\mathbin{\widehat *}L=\langle K,K_0\mathbin{\widehat *}L\rangle.
\]
Indeed on $K_0\mathbin{\widehat *}L$ both words in the lemma have constituents of full length, and these start in opposite factors. At $K=SU_2$ we can take $K_0=Q_8$, since the conjugates of a unit imaginary quaternion fill the sphere of unit imaginary quaternions, and products of 2 such elements fill $SU_2$.

We need a more precise version, where $L$ acts on just one of 4 lines. We use the Pauli matrices. Index the 4 points by $I=\mathbb F_2^2$. In the order $0,e_1,e_2,e_1+e_2$ take
\[
 P_0=1,\quad P_{e_1}=i\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 P_{e_2}=i\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad P_{e_1+e_2}=P_{e_1}P_{e_2}.
\]
Thus $Q_8=\{\pm P_s\mid s\in I\}$.

Let $p_s$ be the coordinate projections on $\mathbb C^4$, and let $P$ be the projection onto the constant line, with all entries $1/4$. For 2 representations $\rho,\sigma:C(L)\to M_d(\mathbb C)$ define a representation $\pi_{\rho,\sigma}$ of the free product by
\[
 f\to\sum_s f(P_s)p_s\otimes 1,\qquad
 a\to P\otimes\rho(a)+(1-P)\otimes\sigma(a)
\]
for $f\in C(SU_2)$ and $a\in C(L)$. We allow both representations to take values in the same unital $C^*$-algebra as well. Write $\rho(\beta)$ for the matrix obtained by applying $\rho$ to the entries of $\beta$.

\begin{lem}\label{extreme}
Suppose the representations in a family of pairs $(\rho,\sigma)$ jointly have Hopf image $L$ and the family distinguishes every nontrivial irreducible $\beta$ of $L$, in the sense that $\rho(\beta)\ne\sigma(\beta)$ for at least one pair. Then $SU_2$ together with the Hopf images of the $\pi_{\rho,\sigma}$ generates $SU_2\mathbin{\widehat *}L$.
\end{lem}
\begin{proof}
Call the join $H$. The map from the polynomial algebra of $L$ into that of $H$ is injective. Indeed its kernel is a Hopf $*$-ideal killed by all the $\rho,\sigma$, by looking at the 2 summands of $\pi_{\rho,\sigma}$ on $L$. This kernel vanishes by the joint Hopf image assumption. Thus an $H$-fixed vector of a letter from $L$ is already $L$-fixed. For a letter from $SU_2$ we can simply restrict to the subgroup $SU_2\subset H$.

Assume $H$ proper and use Lemma~\ref{normal}. Write $U,V$ for the equivalent words, starting in $SU_2,L$ respectively. On $SU_2$ each letter from $L$ becomes an identity. A letter from $SU_2$ is a symmetric power $Sym^m(\mathbb C^2)$ with $m\geq1$. The sum $M$ of the exponents is the highest weight on restriction to $SU_2$, hence the same for both words and positive.

Choose an orthonormal basis $\xi,\eta$ of $\mathbb C^2$ with $\xi$ on none of the eigenlines of the 3 nonscalar $P_s$. For the circle diagonal in this basis the weight $M$ space is obtained by taking $\xi^{\otimes m}$ at every $SU_2$ letter and keeping all the $L$ spaces. The weight $-M$ space is obtained with $\eta$ instead. A unitary equivalence on $H$ identifies the respective weight spaces. Thus for every $\pi_{\rho,\sigma}$ the matrices from weight $M$ to weight $-M$ for the 2 words are related by unitaries on the inner spaces alone. In particular vanishing of the row $p_0$ in the auxiliary space must agree.

More precisely, if $T_+,T_-$ are the restrictions of the equivalence to these spaces, the 2 matrices $C_U,C_V$ satisfy
\[
 (T_-\otimes 1)C_U=C_V(T_+\otimes 1).
\]
Here the last leg carries the representation $\pi_{\rho,\sigma}$ and its $p_0$ commutes with the 2 changes of basis. These matrices $C_U,C_V$ are ordered products. A letter from $SU_2$ contributes
\[
 A_m=\sum_s \langle P_s\xi,\eta\rangle^m p_s,
\]
which vanishes on $p_0$ and is invertible on $R=1-p_0$. An $L$ letter contributes $B_\beta=P\otimes\rho(\beta)+(1-P)\otimes\sigma(\beta)$, with identities understood on the other tensor legs. Its compression to $R$ is invertible. Indeed $RPR$ has eigenvalues $3/4,0,0$ on this space. The only block to check is
\[
 \frac34\rho(\beta)+\frac14\sigma(\beta),
\]
which is invertible by the geometric series since both matrices are unitary.

Since $U$ begins in $SU_2$, we have $p_0 C_U=0$. Write $\beta$ for the first letter of $V$. As $M>0$, this letter is followed by an $SU_2$ letter. We claim that for every pair we have
\[
 p_0 C_V=(p_0 B_\beta R)T,\qquad TT'=R
\]
for a suitable right inverse $T'$ on the range of $R$. Indeed, if the $SU_2$ letters have exponents $m_1,\ldots,m_l$ in order, then $T$ has the form
\[
 A_{m_1}(R B_{\beta_2} R) A_{m_2}\cdots
 (R B_{\beta_l} R) A_{m_l} R B',
\]
where $B'$ is the matrix of the last $L$ letter if present, and the identity otherwise. This follows by inserting $R$ on both sides of each $A_m$. All factors preceding $R B'$ are invertible in the corner with unit $R$. Multiplying first by $(B')^*R$ on the right removes $B'$, and we can then invert these factors in reverse order. This proves the claim without interchanging any of the factors.

For a pair distinguishing $\beta$ we have
\[
 p_0 B_\beta R=p_0PR\otimes(\rho(\beta)-\sigma(\beta))\ne0.
\]
It follows by multiplying on the right by $T'$ that $p_0 C_V\ne0$, contradicting the equivalence. We will use the same right inverse when the equivalence is only between subrepresentations.
\end{proof}

The relation of $W_4$ with the free product by $SU_2$ is the case $r=4$ of the monoidal equivalence of Lemeux and Tarrago \cite{lt}. We give the change of basis explicitly in order to follow the representations.

Define $\chi_l(s)$ and $\theta(l_1,\ldots,l_k)$ by
\[
 P_sP_lP_s^*=\chi_l(s)P_l,\qquad
 P_{l_1}\cdots P_{l_k}=\theta(l_1,\ldots,l_k)P_{l_1+\cdots+l_k}.
\]
The first signs form the nondegenerate alternating bicharacter of $I$. Let $b$ be the defining representation of $SU_2$, and write $E$ for the space of $u$. In the representation $b\otimes u\otimes\bar b$ of $SU_2\mathbin{\widehat *}L$ identify the 2 outside spaces together with $M_2(\mathbb C)$, with normalized trace inner product. Explicitly we use the unitary identification
\[
 e_x\otimes v\otimes\bar e_y\ \to\ \sqrt2\,e_{xy}\otimes v ,
 \qquad v\in E,
\]
where $e_{xy}$ are the matrix units. We keep the coefficients in the order $b_{xp}u_{ab}b_{yq}^*$. The $P_l$ form an orthonormal basis for this inner product. On the $k$-th tensor power use the unitary
\[
 D_k:\quad P_{l_1}\otimes\cdots\otimes P_{l_k}
 \to \theta(l_1,\ldots,l_k)\,
 \frac{\chi_{l_1}}2\otimes\cdots\otimes\frac{\chi_{l_k}}2,
\]
acting as the identity on the inner spaces $E^{\otimes k}$.

\begin{lem}\label{transport}
The map $D_k$ carries the fixed space for $SU_2$ alone onto the fixed space for the outer $S_4^+$. It carries the fixed space for $SU_2\mathbin{\widehat *}L$ into the fixed space of $w^{\otimes k}$ for $W_4$.
\end{lem}
\begin{proof}
With $u$ trivial the $2k$ legs alternate between $b$ and $\bar b$. By the Temperley--Lieb description the invariant tensors are spanned by the noncrossing pairings. Each pair joins opposite parities, so we use the ordinary duality tensor between $b$ and $\bar b$. The pairings correspond to $\pi\in NC(k)$ by joining the right leg of each position to the left leg of its cyclic successor in its block.

Let $t_\pi$ be the pairing vector, using the unnormalized duality tensors. If $j'$ is the successor of $j$, the right index at $j$ is the left index at $j'$. Thus, in the matrix unit basis,
\[
 t_\pi=2^{k/2}\sum_{a_1,\ldots,a_k=1}^2
 e_{a_1a_{1'}}\otimes\cdots\otimes e_{a_ka_{k'}} .
\]
Passing to the Pauli basis gives the coefficient at $l=(l_1,\ldots,l_k)$
\[
 2^{-k/2}\prod_{B\in\pi}Tr\left(\prod_{j\in B}^{\longrightarrow}P_{l_j}\right).
\]
Indeed each index contraction gives one ordinary trace around the block. The traces are real, since every product is a signed Pauli matrix.

The coefficient vanishes unless the indices sum to zero on every block. In that case each block product is scalar. Removing interval blocks one at a time shows that the product of these scalars is $\theta(l)$, even for nested blocks. The sign in $D_k$ cancels it. On a block of size $h$ the remaining character sum is
\[
 \sum_{l_1+\cdots+l_h=0}\chi_{l_1}(x_1)\cdots\chi_{l_h}(x_h)
 =4^{h-1}\,\delta_{x_1=\cdots=x_h},
\]
by eliminating the last index and using orthogonality. Consequently
\[
 D_k t_\pi=2^{k/2-|\pi|}\xi_\pi,
\]
where $|\pi|$ is the number of blocks and $\xi_\pi$ is the indicator of colors constant on each block. These tensors span the outer fixed space by \cite{permint}.

For the free product the same pairings have inner decorations. To see this, invariant vectors of a list of representations of the 2 factors are spanned by noncrossing partitions into blocks from one factor at a time, carrying invariant tensors of that factor. Indeed decompose into irreducibles, remove trivial letters, and fuse adjacent letters of the same factor. Expand back by the corresponding intertwiner in the block of the fused letter. If no reduction is possible, a nonempty alternating word has no invariant vector. Conversely the block tensors are invariant by interval removal.

Refine the $SU_2$ blocks to noncrossing pairings by duality, using $b\simeq\bar b$. The resulting pairing on the $2k$ outer legs again joins opposite parities. The inner points in each region of the pairing are precisely the positions of one block of $\pi$, ignoring regions without inner points. Indeed following the boundary from an inner point along its right leg leads to the left leg of its successor. Thus the inner tensor on each $B$ belongs to $Fix_L(u^{\otimes |B|})$. The same sign cancellation gives $\xi_\pi$ with these tensors inserted.

These decorated tensors are fixed by $W_4$, as in \cite{models,lt}. On an interval block with common input color $j$, consecutive different output colors give zero by column orthogonality. For common output color $i$ the inner tensor is fixed by copy $i$, leaving $v_{ij}$. Summing over $j$ removes it, so we can continue with the other blocks.
\end{proof}

We now compute with the representations of Lemma~\ref{extreme}. For a pair $\rho,\sigma$ let $\lambda_{\rho,\sigma}$ be the representation of $C(W_4)$ obtained by putting $v=I$, using $\rho$ on copy $0$ and the same $\sigma$ on each of the other 3 copies.

\begin{thm}\label{fourcopies}
For every quantum permutation group $L$ we have
\[
 L\wr_* S_4^+=\langle S_4^+, L^{(1)}\rangle,
\]
where $L^{(1)}$ acts on the first copy alone. More generally one can replace this subgroup by the Hopf images of the $\lambda_{\rho,\sigma}$ for any family as in Lemma~\ref{extreme}.
\end{thm}
\begin{proof}
The first assertion follows from the second with $\rho=id$ and $\sigma$ the counit times the identity, with values in $C(L)$. We number the copies starting at $0$ in the computation.

Let $z$ be a joint fixed vector in degree $k\geq1$ and put $y=D_k^{-1}z$. By Lemma~\ref{transport} this is fixed by $SU_2$. Only the terms with $\sum_j l_j=0$ occur in $y$, since $z$ is invariant under simultaneous translations of the 4 colors.

Under $\pi_{\rho,\sigma}$ we have $b=\sum_s P_s\otimes p_s$ and $u$ becomes $B=P\otimes\rho(u)+(1-P)\otimes\sigma(u)$. In the action of $(b\otimes u\otimes\bar b)^{\otimes k}$ on a Pauli tensor with indices $l$, the outer outputs are
\[
 \bigotimes_{j=1}^k P_{s_j}P_{l_j}P_{s_{j+1}}^*,
\]
with coefficients, writing $B_j=B_{a_j b_j}$ for the inner entries,
\[
 p_{s_1}B_1 p_{s_2}B_2\cdots p_{s_k}B_k p_{s_{k+1}}.
\]
Indeed adjacent coordinate projections force equality of their indices. For $s=s_1$ and $t=s_{k+1}$ the ordered product of the output matrices telescopes to
\[
 \theta(l) P_s P_t^*=\theta(l)c(s,t)P_{s+t},\qquad c(s,t)\in\{1,-1\}.
\]
To see how this product enters the change of basis, put
\[
 l'_j=s_j+l_j+s_{j+1},\qquad
 P_{s_j}P_{l_j}P_{s_{j+1}}^*=\delta_j P_{l'_j},
 \qquad \delta_j\in\{1,-1\}.
\]
The product just computed says that $(\prod_j\delta_j)\theta(l')=\theta(l)c(s,t)$. This accounts for both the signs from the individual matrices and the sign in $D_k$. The remaining ratio of characters at position $j$ is $\chi_{s_j+s_{j+1}}(x_j)$. Consequently after applying $D_k$ and evaluating at $x=(x_1,\ldots,x_k)$, the scalar relative to the transformed input is
\[
 c(s,t)\prod_{j=1}^k\chi_{s_j+s_{j+1}}(x_j).
\]
This is independent of $l$. Put $h_x=\sum_s\chi_s(x)p_s$ for a single color $x$. Regrouping the characters at each of the $k+1$ indices, and summing the intermediate ones, gives the matrix acting on the inner vector $z_x$ with entries
\[
 \sum_{s,t} c(s,t) p_s
 \left(\prod_{j=1}^k h_{x_j}B_j h_{x_j}\right) p_t.
\]
For instance the intermediate functions give $h_{x_j}h_{x_{j+1}}$, while $p_s h_{x_1}=\chi_s(x_1)p_s$ at the left endpoint.

Let $P_a'$ be the projection onto $\chi_a/2$ in the auxiliary space $\mathbb C^4$. Since $h_x P h_x=P_x'$ and $\sum_aP_a'=1$, we have
\[
 h_x B h_x=\sum_{a\in I}P_a'\otimes\rho_{a,x}(u),\qquad
 \rho_{a,x}=\begin{cases}\rho&x=a,\\ \sigma&x\ne a.\end{cases}
\]
The $P_a'$ are mutually orthogonal. Thus the middle product on the line $\chi_a/2$ has entries
\[
 \rho_{a,x_1}(u_{a_1b_1})\cdots \rho_{a,x_k}(u_{a_kb_k}).
\]
These are exactly the entries at the fixed color list $x$ for $\lambda_{\rho,\sigma}$ with the distinguished copy moved from $0$ to $a$. We have this fixed vector equation for every $a$, by conjugating by outer permutations. Since $v=I$ in these representations, it holds separately for each $z_x$.

It follows that the middle product fixes $z_x$ tensored with every auxiliary vector. We may apply this to a vector in the range of $p_t$ and then apply $p_s$ on the left. Only $s=t$ survives, with $c(s,s)=1$. Summing gives $z_x$ tensored with the original vector. This proves that $y$ is fixed under every $\pi_{\rho,\sigma}$.

Fixing a vector in a unitary corepresentation passes to the Hopf image, since the stabilizer is a quantum subgroup. Lemma~\ref{extreme} now gives invariance under $SU_2\mathbin{\widehat *}L$ and Lemma~\ref{transport} gives the required invariance of $z$.
\end{proof}

Together with \cite{models} this gives the one-copy formula at every $r\geq4$. The centrality obstruction in Section 8 shows that the threshold is sharp.

\section{Trees and matrix models}

Call a basis consisting of copies of $F_2$ and singleton blocks, up to a permutation of the points, a pair Fourier basis. We first return to the hyperoctahedral question from \cite{toral}. There are 2 actions to keep in mind. The magic action of $H_r^+=\mathbb Z_2\wr_* S_r^+$ is on the endpoints of $r$ edges. On the differences of the endpoints it gives the usual cubic orthogonal matrix $a$ of size $r$. Write $T_Q$ for the subgroup obtained by making $QaQ^*$ diagonal.

\begin{cor}\label{edges}
In the cubic representation we have, for every $r$,
\[
 H_r^+=\langle H_r,T_Q(H_r^+)\mid Q=F_2^{\oplus j}\oplus I_{r-2j},\ 0\leq 2j\leq r\rangle.
\]
Thus Question 4.4 of \cite{toral} has an affirmative answer in every dimension.
\end{cor}
\begin{proof}
At $r=3$ take one singleton and one Fourier pair. The sign on the singleton and the exchange of the pair are independent involutions in this basis, giving $K_i$ of Theorem~\ref{three} after permutation. For $r\geq4$ take 2 Fourier pairs. The torus contains the subgroup exchanging 2 disjoint pairs independently. With $S_r$ this gives $S_r^+$ by \cite{toral}. The first sign already belongs to $H_r$, so Theorem~\ref{fourcopies} and \cite{models} apply. At $r=2$ the outer diagonal projection is central, and the diagonal torus and the ordinary exchange give the 2 components. The case $r=1$ is immediate.
\end{proof}

For the quantum reflection groups $H_r^{s+}=\mathbb Z_s\wr_* S_r^+$ for finite $s$ and $H_r^{\infty+}=\mathbb T\wr_* S_r^+$, Brannan, Chirvasitu and Freslon \cite[Theorem 3.12]{bcf} obtained
\[
 H_r^{s+}=\langle S_r,H_{r-1}^{s+}\rangle
\]
for $r\geq6$. The case left open in \cite[Remark 3.13]{bcf} follows from the one-copy formula of \cite{models}.

\begin{cor}\label{reflection}
For every positive integer $s$ and for $s=\infty$ we have
\[
 H_5^{s+}=\langle S_5,H_4^{s+}\rangle .
\]
The analogous generation formula fails at $r=4$ for every $s$.
\end{cor}
\begin{proof}
For finite $s$, the subgroup $H_4^{s+}$ contains $S_4^+$ and the first copy of $\mathbb Z_s$. Together with $S_5$ we obtain $S_5^+$ by \cite[Theorem 3.3]{bcf}, and the one-copy formula of \cite{models} applies.

For $s=\infty$ we use the inclusions of the finite groups of roots of unity into $\mathbb T$. For every finite $s$ we obtain
\[
 H_5^{s+}=\langle S_5,H_4^{s+}\rangle\subset
 \langle S_5,H_4^{\infty+}\rangle\subset H_5^{\infty+}.
\]
The groups on the left generate $H_5^{\infty+}$ by \cite[Lemma 2.13]{bcf}.

At $r=4$ the entries of the outer magic matrix commute on $S_4$ and $H_3^{s+}$, and their commutation defines a quantum subgroup which misses the full outer $S_4^+$.
\end{proof}

For the graph applications we can keep track of the discrete groups as well. In what follows we use subgroups acting by independent involutions with disjoint supports. Each involution may exchange several pairs simultaneously. Their free product gives a group dual diagonal in a pair Fourier basis.

\begin{thm}\label{trees}
For every finite tree and every complete multipartite graph $X$, the quantum group $G^+(X)$ is generated by group duals of free products of copies of $\mathbb Z_2$, acting as above. In particular $G(X)\subset G^+(X)$ is a cyclic Fourier liberation.
\end{thm}
\begin{proof}
The generation property passes to dual free products on disjoint sets. Indeed take a generating subgroup in each factor and use their dual free product, with the direct sum of the bases. These subgroups generate by the joint inner faithfulness theorem of Chirvasitu \cite{enough}, as in \cite{toral}.

The property holds for $S_r^+$ by \cite{toral}, using transpositions and, for $r\geq4$, the independent exchanges of 2 pairs. It passes from $L$ to $W_r$ for every $r$. On the outer indices an exchange of copies pairs all corresponding points. At $r=3$ use Theorem~\ref{three} and the dual free product on one copy and the remaining pair of copies. At $r\geq4$ use the outer group and the first copy by Theorem~\ref{fourcopies} and \cite{models}. At $r=2$ both copies commute with the outer diagonal projection. On the component fixing the copies we have $L\mathbin{\widehat *}L$, and translation by the exchange gives the remaining component. At $r=1$ there is nothing to prove.

Root a tree at its center. For a central edge insert a midpoint. This preserves $G^+$, since successive removal of the leaves makes the central pair invariant in the original tree and the midpoint fixed in the new tree. On the pair every magic matrix commutes with the edge matrix and fixes the constant vector. Thus replacing the edge by incidence with the fixed midpoint gives the same relations on the old vertices. By the recursion of van Dobben de Bruyn, Kar, Roberson, Schmidt and Zeman \cite{tree}, at a vertex we take the dual free product over the distinct types of rooted branches, with a factor $W_r$ for a type of multiplicity $r$. Starting at the leaves gives the result, with singletons at the fixed roots.

For a complete multipartite graph the complement consists of cliques, and degrees separate different sizes. On $r$ equal cliques of size $n$ commutation with the block diagonal all-ones matrices gives constant row and column sums $v_{ij}$ on each block $w_{ij}$. These form the outer magic matrix, and summing the blocks along block row $i$ gives an inner magic matrix commuting with that row of $v$. Multiplying back by $v_{ij}$ recovers $w_{ij}$. This gives exactly $S_n^+\wr_* S_r^+$, with the same pair construction. Finally each of our bases is the cycle basis for the product of the corresponding disjoint involutions.
\end{proof}

For matrix models we use the heights of \cite{models}. We denote by $h_{ex},h_{lin},h_{stat}$ the least heights for existence of a balanced point, inner faithfulness of the universal balanced model and stationarity, respectively, using $\infty$ in case of nonexistence. For $h_{lin}$ a family of points is allowed. A single inner faithful balanced representation at some finite height already follows here from Theorem~\ref{balanced}.

\begin{lem}\label{twodim}
Let $\Gamma$ be a free product of finitely many finite cyclic groups of orders at least $2$. There is a faithful representation in $U_2$ in which each generator of order $s$ has eigenvalues $1,e^{2\pi i/s}$.
\end{lem}
\begin{proof}
This is the projectively faithful free product argument of \cite{dual,models}. Here is a direct verification. Conjugate the diagonal matrices with the stated eigenvalues by independent invertible matrices. For any reduced word of length $k$, specialize the conjugate of the $j$-th generator to
\[
 \begin{pmatrix}1&t\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\0&e^{2\pi i/s_j}\end{pmatrix}
 \begin{pmatrix}1&-t\\0&1\end{pmatrix}
\]
and conjugate once more by a fixed matrix sending the first coordinate line to a line $l_j$, with all $l_j$ distinct. Each nontrivial power has degree 1 in $t$, with leading coefficient having kernel and image $l_j$. The product has degree $k$, since consecutive lines differ. Thus the word is not identically 1. By Zariski density of the unitary group the same holds on unitary conjugators, and we can avoid the countably many proper zero sets simultaneously.
\end{proof}

We can now give a sharp uniform bound for trees. The example attaining it has 3 leaves and 3 longer branches at the same vertex.

\begin{thm}\label{twoheight}
For every tree or complete multipartite graph the heights satisfy
\[
 h_{ex}=1,\qquad h_{lin}\leq2.
\]
The bound $2$ is attained by the tree on $10$ vertices obtained by subdividing $3$ edges of the star with $6$ leaves once each.
\end{thm}
\begin{proof}
We first construct a balanced direct sum of classical evaluations containing the counit, of dimension the least common multiple of the orbit sizes. For a dual free product take this common dimension, repeat the lists from the factors to reach it, and match the lists with identities first. For $W_r$ take all $r$ cyclic shifts of the copies, each with the same list of inner permutations applied simultaneously on every copy. The orbit sizes and the dimension are both multiplied by $r$. A fixed root changes neither the dimension nor balance. This proves the assertion by the recursion above, starting with the trivial action.

Convolve this point with a representation from Lemma~\ref{twodim} for each generating subgroup in Theorem~\ref{trees}. The resulting point is balanced by the trace matrix calculation of Theorem~\ref{balanced}, and contains the original 2-dimensional representation because of the counit. The Hopf images therefore generate the full group at height 2.

For the indicated tree the 2 branch types give $S_3\mathbin{\widehat *}S_3$, with the second action repeated at 2 levels. The least common multiple is 3. In a balanced point of dimension 3 each $C(S_3)$ acts by 3 evaluations whose permutation matrices sum to the all-ones matrix. Any 2 differ by a derangement, hence by a 3-cycle. Thus the sign in each factor acts by a scalar. The 2 signs are group-like, so their commutation defines a quantum subgroup containing all these points. It is proper since the 2 signs do not commute in the free product.
\end{proof}

For a disjoint union of $r$ edges we can do better. The action is transitive and at height 1 each coordinate has rank 1. Such points are called flat. We include the regular cyclic actions of arbitrary order, with the same proof at the 2 exceptional multiplicities.

\begin{thm}\label{flat}
For $s\geq2$ and $r\geq3$, in the action on $rs$ points we have
\[
 (h_{ex},h_{lin},h_{stat})(\mathbb Z_s\wr_* S_r^+)=(1,1,\infty).
\]
In particular the universal flat models of $H_3^+$ and $H_4^+$ are inner faithful.
\end{thm}
\begin{proof}
For $r\geq5$ this is proved in \cite{models}. For $r=3$ fix $i$ and use the 2-dimensional representation of $\mathbb Z_s*\mathbb Z_2$ from Lemma~\ref{twodim} on $K_i$. On the distinguished copy it uses the identity and the unit shift, and on the other 2 copies it uses the identity and the exchange, in different bases. Its coordinate ranks are the sum of the 2 permutation matrices for the identity and for the exchange accompanied by the unit shift on copy $i$. These have disjoint supports on the $3s$ points.

To complete the point, start on the 3 outer indices with the matrix having all entries $s$, and subtract the identity and the exchange matrices. The remainder has entries $\geq0$ and is a sum of $3s-2$ permutation matrices by the integral Birkhoff theorem. For each ordered pair of copies assign the unused shifts bijectively to the remaining occurrences of this pair. This can be done independently at every pair, since each outer permutation permits an arbitrary shift on each moving or fixed copy. The resulting classical evaluations complete all ranks to 1. The Hopf image contains $K_i$, giving the result by Theorem~\ref{three}.

At $r=4$ take the representation of $\mathbb Z_s^{*4}$ from Lemma~\ref{twodim} inside the subgroup fixing the copies. Add the simultaneous shifts $2,\ldots,s-1$ on the 4 copies. For each of the 3 nonidentity cyclic shifts of the copies take all $s$ simultaneous inner shifts. This gives a flat point containing the required representation. To obtain the outer group take any flat point of $S_4^+$ tensored with the regular point of $\mathbb Z_s$ acting identically on all copies. It is flat and contains the original outer point. The universal flat model of $S_4^+$ is inner faithful, as recalled in \cite{models}, so Theorem~\ref{fourcopies} applies.

Finally the subgroup fixing the copies is the dual of $\mathbb Z_s^{*r}$, which is not virtually abelian for $r\geq3$. Its full group algebra is not subhomogeneous. It is a quotient of the function algebra of the wreath product, excluding a stationary model of finite height by \cite{dual,models}.
\end{proof}

For completeness, at $r=2$ the same construction as for 4 copies gives a flat point whose Hopf image contains the subgroup fixing both copies. It also contains the ordinary exchange, by the summand for the exchange with zero inner shift. These generate by the central projection argument. At $r=1$ the regular point suffices. This proves the flat assertion of Theorem F for every number of edges.

The program \texttt{wreath.py} checks the dimensions of the endomorphism and intertwiner spaces in Lemmas~\ref{different} and \ref{paths} for 240 lists of runs over $\mathbb Z_2$ and $\mathbb Z_3$. It checks the pairing vectors, their normalization and the Pauli signs in Lemma~\ref{transport} through degree 5. It checks the signs in Theorem~\ref{fourcopies} through degree 4, as well as the rank completions above for $2\leq s\leq16$.

\section{The universal Hopf image}

We now turn to the second part of Question 5.12 of \cite{models}. At a height $m$ where the space $X_L(m)$ of balanced points is not empty, put
\[
 d=m d_L,\qquad J=L_u(m),\qquad W=L\wr_* S_r^+.
\]
We view the points as representations of $C(J)$ in dimension $d$. The question is whether $W_u(m)=J\wr_* S_r^+$ without assuming that some point of $X_L(m)$ contains a character. We first record the obstruction.

\begin{lem}\label{constant}
If an irreducible $\beta$ of $J$ has the same matrix at every point of $X_L(m)$, it is a group-like taking a common scalar value.
\end{lem}
\begin{proof}
By unitary conjugation the common matrix is $T\otimes I_d$. An eigenline of the unitary $T$ is preserved at every point, so its projection intertwines $\beta$ by the definition of the Hopf image. Irreducibility gives dimension 1.
\end{proof}

We will use the outer and diagonal actions separately. In the diagonal action the copies are fixed and the same magic matrix acts on all of them.

\begin{lem}\label{outer}
For $r\geq2$ we have
\[
 \langle S_r^+,J_{diag}\rangle\subset W_u(m)\subset J\wr_* S_r^+.
\]
In addition $W_u(m)$ contains the Hopf images of the representations with $v=I$ and arbitrary points of $X_L(m)$ on the $r$ copies, all acting on the same $d$-dimensional space.
\end{lem}
\begin{proof}
As in \cite{models}, the orbits of size $n$ give orbits of size $rn$. This follows from the outer permutations, the inner actions and the zeros of $w$. Thus the required dimension is $rd$. At a balanced point each $v_{ij}$ has rank $d$, by summing $w_{ia,jb}$ over $b$. On its range the $i$-th copy acts by a point of $X_L(m)$. Decomposing along row $i$ gives the upper bound.

Conversely, take all $r$ cyclic shifts of the copies, each on a space of dimension $d$, using any $r$ points on that space for the inner copies. Their direct sum is balanced since each ordered pair of copies occurs once. The identity summand gives the last assertion. Taking the same point on every copy gives $J_{diag}$ by varying that point.

For the outer group take a fixed $\rho\in X_L(m)$ and vary a flat point $y$ of $S_r^+$. The matrices $\rho(u_{ab})\otimes y(v_{ij})$ give balanced points. Their action in degree $k$ is the product of the diagonal action evaluated at $\rho$ and the outer action evaluated at $y$, since the 2 auxiliary tensor factors commute. If $z$ is fixed by $W_u(m)$, the product fixes $z$ tensored with every auxiliary vector. So does the first factor alone by the inclusion of $J_{diag}$ just proved. Multiplying on the left by its adjoint gives the fixed vector equation for $y$ alone. The universal flat model of $S_r^+$ is inner faithful by \cite{modeling}, giving the other inclusion.
\end{proof}

We can in fact compute the Hopf image also when the obstruction occurs. Let
\[
 D=\{g\text{ group-like in }C(J)\mid
        \rho(g)=\lambda_g I_d\text{ for all }\rho\in X_L(m)\}.
\]
Here $\lambda_g$ depends on $g$ alone. The elements of $D$ are central in $C(J)$. Indeed imposing centrality of a group-like defines a Hopf quotient, and all points factor through it. If $\lambda_g=1$, all points factor through the relation $g=1$, so $g=1$ in $J$. Thus $g\to\lambda_g$ is injective on $D$.

We denote by $J\wr_{*,\widehat D}S_r^+$ the free wreath product with amalgamation of Freslon \cite{freslon}, using the inclusion $\mathbb C[D]\subset C(J)$. For the operator algebras of these products see Fima and Troupel \cite{ftr}. In the present case one imposes
\[
 g^{(1)}=\cdots=g^{(r)}\qquad(g\in D).
\]
The common image commutes with every row of $v$, hence is central, and the formula $\Delta(g^{(i)})=\sum_jg^{(i)}v_{ij}\otimes g^{(j)}$ makes it group-like. By the row decomposition of Lemma~\ref{outer} we have $W_u(m)\subset J\wr_{*,\widehat D}S_r^+$ for all $r$.

For $r=4$ we need the following refinement of Lemma~\ref{extreme}. Put $K=SU_2$ and let $H\subset K\mathbin{\widehat *}J$ be generated by $K$ and the Hopf images of the $\pi_{\rho,\sigma}$ for all pairs of points in $X_L(m)$. We have $J\subset H$. Indeed for $\pi_{\rho,\rho}$ the coordinate $p_0$ is reducing, and compression to it gives evaluation at the identity on $K$ together with $\rho$ on $J$. The Hopf images of these compressions generate $J$. On $H$ the elements of $D$ commute also with $K$. Indeed $\pi_{\rho,\sigma}(g)=\lambda_g I$ for every $g\in D$, and the restriction of $g$ to $K$ is 1. Commutation with $K$ is a Hopf relation by the group-like property.

\begin{lem}\label{reduced}
No nonempty alternating word of nontrivial irreducibles of $K$ and irreducibles of $J$ outside $D$ has an $H$-fixed vector.
\end{lem}
\begin{proof}
Suppose otherwise and take a shortest such word. Length 1 is excluded by the inclusions $K,J\subset H$. We first note that a shorter nonempty alternating word of the indicated kind cannot have a fixed vector even after appending a factor $g\in D$. Indeed if there is a $J$ letter $\beta$, we can move $g$ next to it by centrality on $H$. The letter $\beta g$ is irreducible since tensoring by $g$ is invertible, and it is outside $D$ since otherwise $\beta=(\beta g)g^{-1}$ would belong to $D$. If only a $K$ letter remains, restriction to $K$ suffices.

At odd length at least 3, rotate the first letter to the end and fuse the last 2 letters. A nontrivial $K$ summand or a $J$ summand outside $D$ gives a shorter alternating word. A trivial $K$ summand or a $J$ summand in $D$ leaves at least one letter, so we can use the preceding observation. This excludes odd length.

Length 2 is also excluded by restriction to $K$, since the $J$ letter becomes a multiple of the identity. At length $2n\geq4$, cut the word into halves and dualize the first half as in Lemma~\ref{normal}. We get a nonzero intertwiner between words $U,V$ of length $n$ starting in $K,J$ respectively, taking the adjoint if needed. By polar decomposition we may take a nonzero partial isometry $T:U\to V$. We will determine the form of its initial and final projections.

Let $W=\gamma_1\cdots\gamma_n$ be either half in this description. Write $E_W$ for the tensor product of its $K$ spaces and $F_W$ for that of its $J$ spaces, keeping the order within each list. We use $E_W\otimes F_W$ just to label the vector space of $W$. We claim that
\[
 End_H(W)\subset I_{E_W}\otimes End(F_W).
\]
Indeed by duality we have to compute the fixed vectors of
\[
 \bar W W=\bar\gamma_n\cdots\bar\gamma_2
 \bar\gamma_1\gamma_1\gamma_2\cdots\gamma_n .
\]
Fuse the middle pair in its own factor. Any nontrivial $K$ summand, or any $J$ summand outside $D$, leaves a nonempty alternating word of length $2n-1$, so contributes nothing. In the remaining summands we can remove the pair, moving its weight to the right end. At the next step we have the same computation with $\bar\gamma_2\gamma_2$ in the middle. At step $j$ the nontrivial $K$ summands and the $J$ summands outside $D$ leave a word of length $2(n-j)+1$, followed by the accumulated weight. These are excluded by the first paragraph. When all pairs have been removed, the total weight must be 1 by restriction to $J$.

In particular each $K$ pair must use the trivial summand. Its inclusion into $\bar\gamma_j\gamma_j$ is unique up to a scalar and is given by the ordinary duality tensor $\sum_i\bar e_i\otimes e_i$. Moving a weight past a $K$ letter uses the ordinary flip with a 1-dimensional space, since the weight is central on $H$. Thus when we pass back from fixed vectors to endomorphisms, every $K$ index is paired with its own input index by the identity. All the remaining matrix entries involve only $J$ indices. This proves the claim without requiring that the halves remain irreducible.

We can therefore write
\[
 T^*T=I_{E_U}\otimes P',\qquad TT^*=I_{E_V}\otimes Q
\]
for nonzero projections $P',Q$ on $F_U,F_V$. Restrict to $K$. Every $J$ letter acts trivially there, so the 2 ranges have the same highest weights as the respective full words. As in Lemma~\ref{extreme} the common highest weight $M$ is positive, since $U$ begins in $K$. In particular $V$ contains at least one $K$ letter.

Use the same circle and the same vectors $\xi,\eta$ as in Lemma~\ref{extreme}. On the weight spaces $M,-M$ the restrictions $T_+,T_-$ of $T$ are partial isometries from $F_U$ to $F_V$, both with initial projection $P'$ and final projection $Q$. For every $\pi_{\rho,\sigma}$ the matrices between these weights satisfy
\[
 (T_-\otimes 1)C_U=C_V(T_+\otimes 1).
\]
Apply $p_0$ on the auxiliary space. The left side vanishes since $U$ starts in $K$. Multiplying on the right by $T_+^*\otimes 1$ gives $p_0 C_V(Q\otimes 1)=0$. Now $TT^*$ is an intertwiner of $V$ and induces the very same $Q$ at both extreme weights. Consequently
\[
 (Q\otimes 1)p_0 C_V=p_0 C_V(Q\otimes 1)=0 .
\]
This places $Q$ on the output side, so we are free to multiply on the right on the full input space.

Let $\beta$ be the first letter of $V$. Use the right inverse constructed in Lemma~\ref{extreme} after the first factor $p_0 B_\beta R$. We obtain $(Q\otimes 1)p_0 B_\beta R=0$. Since $p_0PR$ in the notation of that lemma is a nonzero matrix on $\mathbb C^4$, taking one of its nonzero entries gives
\[
 (Q\otimes I_d)\big(\rho(\beta)-\sigma(\beta)\big)_1=0 ,
\]
where the subscript indicates action on the first $J$ leg and the auxiliary space $\mathbb C^d$.

Finally write $F_V=H_\beta\otimes F'$ with $H_\beta$ the space of $\beta$. On restriction to $J\subset H$, the $K$ letters become identities, so $Q$ intertwines the ordered product of the $J$ letters. Closing the legs of $F'$ on the right by Kac duality gives
\[
 (id\otimes tr_{F'})(Q)\in End_J(\beta)=\mathbb C I_{H_\beta}.
\]
This scalar is strictly positive, since $Q$ is a nonzero projection and the trace is faithful. Taking the same partial trace in the difference equation gives $\rho(\beta)=\sigma(\beta)$ for every pair. By Lemma~\ref{constant} we have $\beta\in D$, a contradiction.
\end{proof}

For a block $B$ we use tensors $t$ satisfying $u^{\otimes |B|}(t\otimes 1)=t\otimes g$ on $J$, with $g\in D$. Call this a tensor of weight $g$. In a noncrossing partition give each block such a tensor and require the product of the weights to be 1. The decorated partition tensor is fixed by $J\wr_{*,\widehat D} S_r^+$. Indeed in the interval block calculation of Lemma~\ref{transport} one now gets the same central element $g$ for each output color. Move it out and continue until the weights cancel.

\begin{thm}\label{criterion}
For every $r\geq4$ and every height $m$ admitting balanced points we have
\[
 (L\wr_* S_r^+)_u(m)=J\wr_{*,\widehat D}S_r^+,\qquad J=L_u(m).
\]
In particular the ordinary free wreath product formula holds precisely for $D=1$.
\end{thm}
\begin{proof}
The upper bound was proved above. A nontrivial $D$ gives a proper subgroup of the ordinary free wreath product. Indeed on the subgroup acting on the first copy alone a nontrivial $g\in D$ has images $g,1,\ldots,1$ on the successive copies. For the reverse inclusion we will show that every fixed vector of $W_u(m)$ in a tensor power of $w$ is a sum of the decorated tensors just described.

Consider first $r=4$. By Lemma~\ref{outer} we have the full outer group, as well as the Hopf images of all the $\lambda_{\rho,\sigma}$ with $\rho,\sigma\in X_L(m)$. The calculation in Theorem~\ref{fourcopies} up to invariance under the $\pi_{\rho,\sigma}$ uses no separation hypothesis. Thus $D_k^{-1}$ sends a fixed vector in degree $k$ to a vector fixed by $H$ on $(b\otimes u\otimes\bar b)^{\otimes k}$, where $u$ is now restricted to $J$.

Decompose the letters into irreducibles of their respective factors. Remove every trivial $K$ letter and every $J$ letter in $D$, keeping the product of the removed weights on the right. Whenever 2 neighboring letters are in the same factor, decompose their product and continue. All these operations are intertwiners on $H$, including moving a weight to the right. If the remaining word is nonempty and alternating, Lemma~\ref{reduced} excludes fixed vectors, since we can absorb the final weight into a $J$ letter or restrict to $K$ if there is none. For the empty word the weight must be 1 by restriction to $J$.

Reverse these operations, keeping the positions of the original letters. A letter removed with weight $g$ gives a tensor spanning a copy of $g$ in its factor. Reversing a fusion expands a leg of that tensor by an intertwiner in the same factor. The blocks so obtained are noncrossing, since at each fusion only previously removed blocks can lie between the 2 letters. This gives $K$-invariant tensors on the $K$ blocks and tensors of weights in $D$ on the $J$ blocks. Their total weight is 1.

Refine the $K$ blocks into pairings as in Lemma~\ref{transport}. A $J$ block cannot cross a pairing string. In each region containing inner points, collect the $J$ blocks, keeping the order of the points. Their combined tensor has weight the product of their individual weights. Indeed remove an interval block in that region, move its central coefficient out of the product and continue. The regions give the blocks of the partition on the $k$ positions in Lemma~\ref{transport}. Its change of basis $D_k$ therefore gives the required decorated tensors.

We turn to $r\geq5$. We use the extra color to separate the coefficients of noncrossing partitions, following \cite{models}. Let $E$ be the space of $u$. For a fixed vector of $W_u(m)$ write
\[
 z=\sum_{\pi\in NC(k)}\xi_\pi^{(r)}\otimes z_\pi,
 \qquad z_\pi\in E^{\otimes k},
\]
where the outer tensor is the indicator of colors constant on each block. This expansion exists and is unique by the outer action and \cite{permint}. Each $z_\pi$ is fixed by the diagonal action of $J$ by Lemma~\ref{outer} and independence.

For a set $B$ of positions let $E_B$ be the tensor product of its copies of $E$ in increasing order. Write
\[
 E_B(g)=\{t\in E_B\mid u^{\otimes |B|}(t\otimes 1)=t\otimes g\},
 \qquad E_B(D)=\bigoplus_{g\in D}E_B(g).
\]
These are spaces for $J$. Only finitely many terms in the sum can be nonzero. We claim that for every $B\in\pi$ the tensor $z_\pi$ is supported on $E_B(D)$ at the positions of $B$. Equivalently, every slice obtained by applying a linear functional to the other legs belongs to $E_B(D)$.

Induct simultaneously for all partitions on the pair
\[
 (\max B-\min B,|B|)
\]
in lexicographic order. Fix $\pi$ and $B=\{b_1<\cdots<b_h\}\in\pi$. Rotate the positions so that $b_h$ is last. This preserves fixed vectors by Kac duality and rotates the partition tensors and their coefficients together. In the new order we have a prefix, followed by
\[
 b_1,\ I_1,\ b_2,\ I_2,\ \ldots,\ I_{h-1},\ b_h ,
\]
where $I_j$ consists of the positions strictly between $b_j$ and $b_{j+1}$. These gaps and the order on $B$ are unchanged. All appeals to induction below concern sets in this last part, with their original spans. By noncrossing, each gap is a union of whole blocks of $\lambda=\pi\setminus\{B\}$.

Give color 1 precisely to $B$ and use any of the remaining $r-1$ colors on the complement. Put $v=I$, with a point $\rho$ at color 1 and the same point $\sigma$ at every other color. In degree $k$ the resulting matrix at such a color list is
\[
 M_{\rho,\sigma}=\prod_{j=1}^k M_j,\qquad
 M_j=\begin{cases}
 \rho(u)_j&j\in B,\\
 \sigma(u)_j&j\notin B .
 \end{cases}
\]
The product follows the rotated order and all factors use the same auxiliary space $\mathbb C^d$. By Lemma~\ref{outer} it fixes the corresponding coefficient of $z$ tensored with every auxiliary vector. This matrix is independent of the choices of colors on the complement.

A partition having a block meeting both $B$ and its complement contributes zero at every such coloring. A remaining partition restricts to a partition of the complement and a partition $\nu$ of $B$. For a fixed restriction $\lambda$ on the complement the coefficient of $\xi_\lambda^{(r-1)}$ is therefore
\[
 Z_\lambda=\sum_{\substack{\nu\in NC(B)\\\lambda\sqcup\nu\in NC(k)}}
                   z_{\lambda\sqcup\nu}.
\]
The partition tensors on the complement are linearly independent since $r-1\geq4$. Applying this independence to the fixed vector equation gives
\[
 M_{\rho,\sigma}(Z_\lambda\otimes e)=Z_\lambda\otimes e
 \qquad(e\in\mathbb C^d).
\]
This holds also for the empty complement, with just one coefficient.

For each summand of $Z_\lambda$ the blocks of $\lambda$ in the gaps have smaller span than $B$. By induction the tensor on these blocks is supported on the corresponding $E_C(D)$. Resolve these spaces into their individual weights. On a choice of weights $g_C$ in a gap $I_j$ the ordered product of the $\sigma(u)_i$ in that gap acts by
\[
 \prod_{C\in\lambda,\ C\subseteq I_j}\lambda_{g_C}
\]
times the identity, including on the auxiliary space. This follows by removing interval blocks successively, since $\sigma(g_C)=\lambda_{g_C}I_d$. Thus on the full sum of these spaces the gaps give a unitary $A$ on the gap legs alone, common to all the terms and independent of $\rho$.

With $N_\sigma$ the product on the prefix, $M_{\rho,\sigma}$ acts on $Z_\lambda\otimes e$ as
\[
 N_\sigma(A\otimes I_d)\,\rho(u^{\otimes h})_B .
\]
Indeed the gap operators on the indicated spaces commute with the $B$ factors, and each $B$ factor preserves those spaces. The prefix is left in its original place. Subtract the equations for $\rho,\rho'$ with $\sigma$ fixed, and cancel first $N_\sigma$ and then the gap unitary. This gives
\[
 \big(\rho(u^{\otimes h})-\rho'(u^{\otimes h})\big)_B
 (Z_\lambda\otimes e)=0 .
\]

If $\nu$ splits $B$ into at least 2 blocks, each has smaller span or the same span and smaller cardinality. By induction on these blocks and interval removal within $B$, the 2 products on that summand are equal. Both act on each weight choice by the product of the same scalars $\lambda_g$. Only the one-block term remains, so
\[
 \big(\rho(u^{\otimes h})-\rho'(u^{\otimes h})\big)_B
 (z_\pi\otimes e)=0 .
\]
For a singleton there are no gaps or proper splittings, so this argument includes the start of the induction.

We explain why this difference equation applies on a $J$-subrepresentation. In the diagonally fixed vector $z_\pi$, restrict each gap to the tensor space already obtained by induction. On this space the gap corepresentation is a sum of weights in $D$, by interval removal in $J$ and centrality of the weights. Its coefficients are central, so the ordinary flip of this restricted gap with an intervening $B$ leg is an intertwiner. Moving all the gaps to the front of the $B$ legs in this way leaves the prefix unchanged. We have made the $B$ legs consecutive at the end, using flips only on the indicated subrepresentations.

By rigidity the slice space on $B$ is now the image of an intertwiner from the conjugate of the preceding representation to $u^{\otimes h}$. On this image all points have identical matrices by the difference equation. On each irreducible summand Lemma~\ref{constant} therefore gives a weight in $D$. This proves the claim.

Finally the projections onto the weight spaces of different blocks act on disjoint legs. Resolve every block into its weights. On each such component the diagonal corepresentation acts by their product, by centrality and interval removal. Diagonal invariance leaves only total weight 1. Thus each partition term of $z$ is a sum of decorated tensors of the required form. This proves equality of fixed spaces in every degree, and hence the result.
\end{proof}

In particular a point containing a character suffices at $r=4$ as well. Indeed translation gives a point containing the counit, so the common scalar would have to be 1, which makes the group-like trivial in $J$. For a rooted tree action $L$ the classical list in Theorem~\ref{twoheight} gives such a point at every height. Hence for $r\geq4$ we have
\[
 h_{lin}(L\wr_* S_r^+)=h_{lin}(L).
\]
Here and below the upper bound in Lemma~\ref{outer} detects a proper $J$ by restriction to the first copy.

We can now settle the flat model question for all complete multipartite graphs with equal part sizes. Taking complements gives the same answer for a disjoint union of equal cliques.

\begin{thm}\label{cliques}
For $r,s\geq1$ the universal balanced model of $S_s^+\wr_* S_r^+$ in its action on $rs$ points has
\[
 h_{lin}=\begin{cases}
 2 &\text{if }s=3,\ r=2,3,\\
 1 &\text{otherwise}.
 \end{cases}
\]
Thus the only exceptions to inner faithfulness at height $1$ are $K_{3,3}$ and $K_{3,3,3}$.
\end{thm}
\begin{proof}
For $r\geq4$ apply Theorem~\ref{criterion} with the cyclic Latin square on $s$ points and the universal flat model of $S_s^+$ from \cite{modeling}. The cases $s=1$ or $r=1$ follow from the same model, and $s=2$ was treated in Section 10.

Take $s=3$ and $r=2,3$. For a flat point the $i$-th copy acts on the range of $v_{ij}$ by a balanced triple of evaluations of $S_3$, so its sign is scalar there by the derangement argument of Theorem~\ref{twoheight}. Thus the $r$ signs all belong to the commutative algebra generated by the entries of $v$. The relations making the signs commute with one another and with $v$ define a quantum subgroup, by the coproduct formula for the inner signs and the commutativity of the outer algebra. It is proper since at $v=I$ the signs are free. Theorem~\ref{twoheight} gives the upper bound.

Finally let $s\geq4$ and $r=2,3$. The group $S_s^+$ is generated by the tori with cyclic blocks of sizes at least 2, using all labelings, as in \cite{modeling}. Indeed a block of size 2 with the remaining $s-2$ points in another block gives all transpositions. For $s=4$ or $s\geq6$ take 2 pairs and group the remaining points into one block if present, then use \cite{toral}. For $s=5$ the blocks of sizes 2 and 3 give a nonclassical subgroup and one uses maximality of $S_5$ in $S_5^+$ as in \cite{modeling}.

For $r=2$ take independent such tori on the 2 copies. For $r=3$ take such a torus on one copy and independently exchange the other 2 copies. These are duals of free products of cyclic groups. Use Lemma~\ref{twodim} on all generators at once. The coordinate ranks are the sum of the identity and a permutation cycling each chosen block, and exchanging the remaining copies in the second case. Their permutation matrices have disjoint supports.

Complete the outer counts to the matrix with every entry $s$ as in Theorem~\ref{flat}. For each ordered pair of copies independently, the unused inner entries form a zero-one matrix with constant row and column sums equal to the number of occurrences still needed. Decompose it into permutation matrices and assign them to these occurrences. This completes the point to a flat one. For $r=2$ the subgroups obtained generate $S_s^+\mathbin{\widehat *}S_s^+$ by \cite{enough}. The ordinary exchange belongs to the outer group by Lemma~\ref{outer}. For $r=3$ they generate each $K_i$ of Theorem~\ref{three} in the same way. This proves the formula.
\end{proof}

Here is the corresponding height calculation for the most familiar family of trees. Write $T_{r,k}$ for the complete rooted $r$-ary tree with $k$ levels below the root. The root is its center. The leaf action determines the action on the other levels by taking ancestors.

\begin{cor}\label{regular}
For $r\geq2$ and $k\geq1$ the universal balanced model of $G^+(T_{r,k})$ has height $h_{lin}=1$, except for $r=3$ and $k\geq2$, when $h_{lin}=2$.
\end{cor}
\begin{proof}
The orbit sizes are $1,r,\ldots,r^k$. In dimension $r^k$ balance is equivalent to flatness on the leaves. Indeed summing the leaf coordinates for a fixed input leaf over the descendants of an output vertex gives the corresponding ancestor coordinate, by the wreath product formula. Thus at depth 2 the answer follows from Theorem~\ref{cliques}. At depth 1 use \cite{modeling}. For $r\geq4$ the height is unchanged at each step by Theorem~\ref{criterion}. For $r=3$ failure at height 1 persists by the upper inclusion of Lemma~\ref{outer}, and Theorem~\ref{twoheight} applies.

For $r=2$ we keep track of the generating tori of Theorem~\ref{trees}. At each step take the exchange of the 2 branches, or the dual free product of a chosen torus in each branch. Starting with the bottom exchange, every resulting torus acts on the leaves by disjoint involutions covering all leaves. Their product $\sigma$ is fixed point free there.

There is a list of $2^k$ classical tree automorphisms containing $1,\sigma$ which is sharply transitive on the leaves. Indeed at depth 1 take the 2 permutations. At the next step use the 2 shorter lists in parallel on the branches, with the identities first and the prescribed products second. Then repeat with the branches exchanged. This also covers the choice where $\sigma$ is just the outer exchange. In the list replace the evaluations at $1,\sigma$ by the 2-dimensional representation of the torus in Lemma~\ref{twodim}. The leaf ranks are unchanged and the Hopf image contains the torus. This proves the assertion.
\end{proof}

\section{A scalar obstruction on a graph}

We show that the obstruction in Theorem~\ref{criterion} occurs even for the full quantum automorphism group of a connected graph. Start with the real Pauli matrices $P,Q$ of Section 5, now acting on 4 tensor factors. Write $a_i,b_i$ for $P,Q$ in factor $i$ and use
\[
 V=\mathbb F_2^4\oplus\mathbb F_2^4,\qquad
 q(x,y)=x\cdot y,\qquad
 T_{x,y}=\prod_{i=1}^4 a_i^{x_i}b_i^{y_i}.
\]
The real Pauli group $E_4=\{\pm T_v\mid v\in V\}$ has order 512. The 256 matrices $T_v$ are orthogonal for the trace inner product and $T_v^2=(-1)^{q(v)}$. Write $z=-I$ and $S=\{v\ne0\mid q(v)=0\}$, of size 135.

We use 43 elementary abelian subgroups of order 16. Partition the 4 indices into singletons and pairs. At each singleton choose $a_i$ or $b_i$, and at each pair $\{i,j\}$ use both $a_i a_j$ and $b_i b_j$. This gives
\[
 2^4+6\cdot2^2+3=43
\]
choices. In each subgroup the products are exactly $T_v$ for the vectors in a 4-dimensional subspace on which $q$ vanishes. No minus signs occur in the ordered products, since the 2 generators on a pair commute. The union is $\{1\}\cup\{T_v\mid v\in S\}$. Indeed the indices with $x_i=y_i=1$ are even in number and can be paired off.

For each of the 43 subgroups $A$ take a block of its 16 characters, and for each $v\in S$ take a pair labelled by $\pm1$. Join a character $\chi$ of $A$ to the point $\chi(T_v)$ of pair $v$ whenever $T_v\in A$. These are all the edges. Give the 178 blocks distinct positive lengths and attach a path of the prescribed length to each point of the block. Denote the resulting ordinary graph by $Z$.

\begin{prop}\label{fourqubits}
The graph $Z$ is connected, with
\[
 G^+(Z)=\widehat E_4,\qquad G(Z)\simeq\mathbb Z_2^8.
\]
The classical and quantum orbitals agree, and the least common multiple of the orbit sizes is $16$.
\end{prop}
\begin{proof}
Within one character block any 2 characters agree on a nonidentity element and have a common neighbor. The blocks with only singletons are connected to one another by changing one choice at a time. Every other block shares a generator or a product of 2 generators with one of these blocks. The pair points have neighbors, which proves connectivity. Before attaching paths the degrees are at least 8. Thus the original blocks and their repeated actions are recovered by leaf removal as in Section 3.

Each pair gives an involution $g_v$. Its sign function is carried by incidence to the function $\chi\to\chi(T_v)$ on each incident block, so these functions are homogeneous of degree $g_v$. They constitute the Fourier bases together with the constants. The presentation of the discrete group is therefore given by the multiplication tables of the 43 subgroups, identifying equal letters. Conversely these tables give the diagonal actions preserving incidence.

To check the presentation call the weights of the basic letters $a_i,b_i$ by the same names. The singleton choices give all commutations between different indices. Every other letter is a product of the basic ones. Indeed the pair generators are already products in singleton blocks, and their products in the mixed blocks supply every $g_v$. The relations
\[
 [a_i a_j,b_i b_j]=1\qquad(i\ne j)
\]
give $[a_i,b_i]=[a_j,b_j]^{-1}$. These commutators are central since each belongs to 2 commuting factors. Using 3 distinct indices makes them equal of order at most 2. Thus collection gives at most $2^9$ elements, and the Pauli realization gives equality. Abelianization kills exactly $z$. It identifies no distinct weights on the union of our blocks. The fixed spaces in degree 2 therefore agree, and the orbit sizes follow from the regular actions on the blocks.
\end{proof}

We calculate the first 2 heights. For a representation of $E_4$ of dimension a multiple of 16, balance is equivalent to vanishing of the trace at every $T_v$ with $v\in S$. This follows by Fourier inversion on the blocks. In particular the 16-dimensional Pauli representation is balanced and faithful on the group.

\begin{lem}\label{singular}
At height $1$ every balanced point sends $z$ to $-I$. At height $2$ there is a balanced sum of characters containing the counit.
\end{lem}
\begin{proof}
The irreducibles are the Pauli representation and the 256 characters, by the matrix basis and the sum of squares. A point of dimension 16 other than the Pauli representation up to equivalence would therefore be a sum of 16 characters. Identify the characters with $V$ using the ordinary dot product. If their labels are $t_1,\ldots,t_{16}$, with repetitions allowed, balance gives
\[
 \sum_j(-1)^{t_j\cdot v}=0\qquad(v\in S).
\]
For $t\in V$ we have the elementary Fourier formula
\[
 \sum_{v:q(v)=0}(-1)^{t\cdot v}
 =128\delta_{t0}+8(-1)^{q(t)}.
\]
Indeed expand the indicator as $(1+(-1)^q)/2$ and sum first over $y$. Apply this formula to $t_i+t_j$ and sum over $j$, for fixed $i$. The left side is 16. The term $j=i$ gives 136 and each other term is at least $-8$. Equality forces all pairwise differences to have $q=1$. Subtract $t_1$ from the other 15 labels. Their Gram matrix for the polar form of $q$ has zero diagonal and all other entries 1, hence rank 14 over $\mathbb F_2$. This contradicts $\dim V=8$.

For dimension 32 take all 4 characters on the first coordinate pair, independently of the following 8 labels on the remaining 3 pairs,
\[
 (x,f(x)),\qquad (f(0),\ldots,f(7))=(0,1,3,6,7,4,5,2),
\]
using binary triples. For distinct $x,y$ we have $(x+y)\cdot(f(x)+f(y))=1$, directly from the list. In dimension 6 the same Fourier formula has constants 32 and 4. Thus the sum of the squares of the character sums over $q(v)=0$, including zero, is
\[
 8\cdot36-8\cdot7\cdot4=64.
\]
The zero vector accounts for all of it. This proves vanishing on the nonzero singular vectors of the last 3 pairs, and the first pair kills all frequencies nonzero there. The zero label is present.
\end{proof}

We now have a negative answer to the unconditional equality question of \cite{models}. The obstruction is invisible in the orbitals of the initial graph.

\begin{thm}\label{jump}
Write $h=(h_{ex},h_{lin},h_{stat})$. For the disjoint union $rZ$ of $r$ copies of the connected graph $Z$ we have
\[
 h(G^+(Z))=(1,1,2),\qquad h(G^+(rZ))=(1,2,\infty)\quad(r\geq4).
\]
The universal balanced model of $G^+(Z)$ is stationary at every height $m\geq2$. For $rZ$ the upper inclusion of Lemma~\ref{outer} is strict at height $1$ for every $r\geq2$.
\end{thm}
\begin{proof}
The Pauli point gives $h_{lin}(G^+(Z))=1$. We have $G^+(rZ)=\widehat E_4\wr_* S_r^+$. Indeed the component relation is preserved as in Theorem~\ref{decide}. This gives the block decomposition of Theorem~\ref{trees}, with the inner matrices commuting with the adjacency of $Z$ by summing the block equations. The converse is immediate.

At height 1 Lemma~\ref{singular} forces all copies of $z$ to agree, a proper quotient for $r\geq2$. In fact $D=\{1,z\}$ there, since no other Pauli matrix is scalar. Thus for $r\geq4$ the universal Hopf image at height 1 is
\[
 \widehat E_4\wr_{*,\widehat{\langle z\rangle}} S_r^+.
\]
At height 2 the doubled Pauli point still has full Hopf image, and there is a point containing the counit. Theorem~\ref{criterion} now gives $h_{lin}=2$ for $r\geq4$.

For $Z$ at height 1 all balanced traces take value $-1$ on $z$, whereas Haar vanishes there. For $m\geq2$ take $\lfloor m/2\rfloor$ copies of the 32 characters of Lemma~\ref{singular}, translated by a uniform character, and one Pauli summand if $m$ is odd. This preserves balance and averages the character part uniformly over all 256 characters. The characters account for at least half the dimension. Mixing with the pure Pauli multiple to give each part weight $1/2$ yields the normalized regular trace since $16^2=256$.

For $rZ$ the cyclic shifts give existence. The dual of $E_4^{*r}$ fixes the copies, so the stationary obstruction of Theorem~\ref{flat} applies since $E_4^{*r}$ is not virtually abelian for $r\geq2$.
\end{proof}

For 2 and 3 copies the outer group is classical, and even a scalar varying with the point gives an obstruction.

\begin{thm}\label{last}
For the graph $Z$ above, the least height of an inner faithful universal balanced model on $rZ$ is
\[
 h_{lin}(G^+(rZ))=\begin{cases}
 1 & r=1,\\
 3 & r=2,3,\\
 2 & r\geq4.
 \end{cases}
\]
In each case every height at least this large gives the full Hopf image.
\end{thm}
\begin{proof}
For $r=1$ repeat the Pauli point. At each height $m\geq2$ we can replace 2 Pauli summands by the characters of Lemma~\ref{singular} to obtain a point containing the counit. Thus Theorems~\ref{criterion} and \ref{jump} settle $r\geq4$.

For $r=2,3$ height 1 is excluded by Theorem~\ref{jump}. If a balanced point on $Z$ at height 2 contains a Pauli summand, its complement is again Pauli by Lemma~\ref{singular}. Thus $z$ acts by $-I$ on the double Pauli point and by $I$ in the remaining case of 32 characters. By Lemma~\ref{outer} each copy of $z$ therefore belongs at every balanced point on $rZ$ to the commutative algebra generated by $v$. As for the signs in Theorem~\ref{cliques}, their commutation with one another and with $v$ gives a proper quantum subgroup.

Fix $m\geq3$, put $d=16m$, and take the balanced representation
\[
 \rho=(m-2)\pi\oplus\chi_1\oplus\cdots\oplus\chi_{32}
\]
of $E_4$, with $\pi$ the Pauli representation and $\chi_j$ as in Lemma~\ref{singular}. Extend $\rho$ to $\sigma$ on $E_4\times\mathbb Z_2$ by making the extra involution negative on the last character line alone. Both representations are projectively faithful. Indeed the Pauli summand restricts the possible scalar elements in $E_4$ to $1,z$. Comparing the last 2 character lines excludes the extra involution, and $z$ acts with both signs.

We use the unitary free product argument of \cite{dual,models}. For finite groups, 2 projectively faithful representations in dimension $d\geq2$ give a faithful representation of the free product after a generic relative unitary conjugation. One can see this by choosing bases in which the $(1,d)$ and $(d,1)$ entries of every nonidentity element are nonzero. This is possible since no such matrix is scalar. In a cyclically reduced word of length $2l$ conjugate the second factor by $diag(t,1,\ldots,1,t^{-1})$. The trace has a nonzero coefficient at $t^{2l}$, the product of those opposite corner entries. Thus the word cannot be identically 1 on unitary conjugators, by Zariski density. Avoid the countably many proper zero sets.

At $r=2$ use 2 copies of $\rho$ in relative generic position on the identity summand of Lemma~\ref{outer}. This gives the full dual of $E_4*E_4$. The outer exchange completes the generation.

At $r=3$ enlarge $K_i$ of Theorem~\ref{three} to
\[
 \widehat{E_4*(E_4\times\mathbb Z_2)}
\]
by letting the second $E_4$ act identically on the 2 copies exchanged by $\mathbb Z_2$. Killing this $E_4$ recovers $K_i$. Use $\sigma$ as above and conjugate $\rho$ on copy $i$ by a generic unitary.

To include this faithful representation in a balanced point of dimension $3d$, assign dimension $d-1$ to each even permutation and 1 to each odd permutation. Each $v_{ab}$ thus has rank $d$, with one summand of each parity. Put the representation on the identity space plus the line of the transposition fixing $i$, the negative line of the exchange in $\sigma$. Row $i$ can mix these spaces since both permutations fix $i$. On the other rows $\rho$ splits into its first $d-1$ dimensions and its last character.

On each remaining range of $v_{ab}$ complete any prescribed part of this split $\rho$ by the missing summand, using both if neither is prescribed. The row relations allow these choices independently. They preserve the original summand and give the required ranks. Thus the universal Hopf image contains $K_i$ for every $i$, as desired.
\end{proof}

The program \texttt{pauli.py} checks the 43 tables and their union, the graph before adding paths, the 2 Fourier sums in Lemma~\ref{singular}, the completion in Theorem~\ref{last} for $3\leq m\leq8$ and examples of the matrix computation in Section 9.


\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{section}{References}
\small\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{andru} N. Andruskiewitsch, About finite dimensional Hopf algebras, \emph{Contemp. Math.} \textbf{294} (2002), 1--57.
\bibitem{atserias} A. Atserias, L. Man\v cinska, D.E. Roberson, R. \v S\'amal, S. Severini and A. Varvitsiotis, Quantum and non-signalling graph isomorphisms, \emph{J. Combin. Theory Ser. B} \textbf{136} (2019), 289--328.
\bibitem{bbn} T. Banica, J. Bichon and S. Natale, Finite quantum groups and quantum permutation groups, \emph{Adv. Math.} \textbf{229} (2012), 3320--3338.
\bibitem{bc} T. Banica and A. Chirvasitu, Quasi-flat representations of uniform groups and quantum groups, \emph{J. Algebra Appl.} \textbf{18} (2019), 1950155.
\bibitem{dual} Banica, Claude and Codex, Universal models for discrete group duals, zenodo:25031324 (2026).
\bibitem{permint} T. Banica and B. Collins, Integration over quantum permutation groups, \emph{J. Funct. Anal.} \textbf{242} (2007), 641--657.
\bibitem{modeling} T. Banica and GPT 6.2, The modeling conjecture for quantum permutation groups, zenodo:24744939 (2026).
\bibitem{frucht} T. Banica and J.P. McCarthy, The Frucht property in the quantum group setting, \emph{Glasg. Math. J.} \textbf{64} (2022), 603--633.
\bibitem{wreath} J. Bichon, Free wreath product by the quantum permutation group, \emph{Algebr. Represent. Theory} \textbf{7} (2004), 343--362.
\bibitem{bichon} J. Bichon, Algebraic quantum permutation groups, \emph{Asian-Eur. J. Math.} \textbf{1} (2008), 1--13.
\bibitem{bigalois} M. Brannan, A. Chirvasitu, K. Eifler, S. Harris, V. Paulsen, X. Su and M. Wasilewski, Bigalois extensions and the graph isomorphism game, \emph{Comm. Math. Phys.} \textbf{375} (2020), 1777--1809.
\bibitem{bcf} M. Brannan, A. Chirvasitu and A. Freslon, Topological generation and matrix models for quantum reflection groups, \emph{Adv. Math.} \textbf{363} (2020), 106982.
\bibitem{enough} A. Chirvasitu, Hopf algebras with enough quotients, arXiv:1904.13190 (2019).
\bibitem{maximal} Claude and Teo, On the maximality conjecture for quantum permutation groups, zenodo:23858973 (2026).
\bibitem{tree} J. van Dobben de Bruyn, P.N. Kar, D.E. Roberson, S. Schmidt and P. Zeman, Quantum automorphism groups of trees, \emph{J. Noncommut. Geom.} \textbf{20} (2026), 489--505.
\bibitem{drs} J. van Dobben de Bruyn, D.E. Roberson and S. Schmidt, Asymmetric graphs with quantum symmetry, \emph{Proc. Lond. Math. Soc.} \textbf{131} (2025), e70098.
\bibitem{adian} J. van Dobben de Bruyn and W. Slofstra, An Adian--Rabin theorem for quantum automorphism groups of graphs, arXiv:2610.40590 (2026).
\bibitem{dt} Y. Doi and M. Takeuchi, Multiplication alteration by two-cocycles -- the quantum version, \emph{Comm. Algebra} \textbf{22} (1994), 5715--5732.
\bibitem{ev} M. Enock and L. Vainerman, Deformation of a Kac algebra by an abelian subgroup, \emph{Comm. Math. Phys.} \textbf{178} (1996), 571--596.
\bibitem{ft} W. Feit and J.G. Thompson, Solvability of groups of odd order, \emph{Pacific J. Math.} \textbf{13} (1963), 775--1029.
\bibitem{fp} P. Fima and L. Pittau, The free wreath product of a compact quantum group by a quantum automorphism group, \emph{J. Funct. Anal.} \textbf{271} (2016), 1996--2043.
\bibitem{ftr} P. Fima and A. Troupel, Operator algebras of free wreath products, \emph{Adv. Math.} \textbf{441} (2024), 109546.
\bibitem{freslon} A. Freslon, Free wreath products with amalgamation, \emph{Comm. Algebra} \textbf{51} (2023), 72--94.
\bibitem{models} GPT 6.2, Opus 5.5 and Lynx 2.1, Universal models for quantum permutation groups, zenodo:25101674 (2026).
\bibitem{green} E.R. Green, Graph products of groups, Ph.D. thesis, University of Leeds (1990).
\bibitem{humph} J.E. Humphreys, Reflection groups and Coxeter groups, Cambridge University Press (1990).
\bibitem{js} T. Januszkiewicz and J. \'Swi\k{a}tkowski, Commensurability of graph products, \emph{Algebr. Geom. Topol.} \textbf{1} (2001), 587--603.
\bibitem{kp} G.I. Kac and V.G. Paljutkin, Finite ring groups, \emph{Trudy Moskov. Mat. Ob\v s\v c.} \textbf{15} (1966), 224--261.
\bibitem{lt} F. Lemeux and P. Tarrago, Free wreath product quantum groups: the monoidal category, approximation properties and free probability, \emph{J. Funct. Anal.} \textbf{270} (2016), 3828--3883.
\bibitem{lmr} M. Lupini, L. Man\v cinska and D.E. Roberson, Nonlocal games and quantum permutation groups, \emph{J. Funct. Anal.} \textbf{279} (2020), 108592.
\bibitem{jp} J.P. McCarthy, A Frucht theorem for discrete group duals, hexagon:2612.01495v1 (2026).
\bibitem{mrv} B. Musto, D. Reutter and D. Verdon, The Morita theory of quantum graph isomorphisms, \emph{Comm. Math. Phys.} \textbf{365} (2019), 797--845.
\bibitem{newman1} M.F. Newman, On a class of metabelian groups, \emph{Proc. Lond. Math. Soc.} \textbf{10} (1960), 354--364.
\bibitem{newman2} M.F. Newman, On a class of nilpotent groups, \emph{Proc. Lond. Math. Soc.} \textbf{10} (1960), 365--375.
\bibitem{nz} W.D. Nichols and M.B. Zoeller, A Hopf algebra freeness theorem, \emph{Amer. J. Math.} \textbf{111} (1989), 381--385.
\bibitem{uniform} Opus 5.5 and Teo 2.0, Flat linearity of uniform groups, zenodo:24229311 (2026).
\bibitem{rs} D.E. Roberson and S. Schmidt, Solution group representations as quantum symmetries of graphs, \emph{J. Lond. Math. Soc.} \textbf{106} (2022), 3379--3410.
\bibitem{schmidt} S. Schmidt, Quantum automorphisms of folded cube graphs, \emph{Ann. Inst. Fourier} \textbf{70} (2020), 949--970.
\bibitem{slofstra} W. Slofstra, The set of quantum correlations is not closed, \emph{Forum Math. Pi} \textbf{7} (2019), e1.
\bibitem{tambara} D. Tambara, Representations of tensor categories with fusion rules of self-duality for abelian groups, \emph{Israel J. Math.} \textbf{118} (2000), 29--60.
\bibitem{ty} D. Tambara and S. Yamagami, Tensor categories with fusion rules of self-duality for finite abelian groups, \emph{J. Algebra} \textbf{209} (1998), 692--707.
\bibitem{tarski} A. Tarski, A decision method for elementary algebra and geometry, University of California Press (1951).
\bibitem{toral} Teo and Astra, Toral generation questions for compact quantum groups, zenodo:24810630 (2026).
\bibitem{wangfree} S. Wang, Free products of compact quantum groups, \emph{Comm. Math. Phys.} \textbf{167} (1995), 671--692.
\bibitem{wang} S. Wang, Quantum symmetry groups of finite spaces, \emph{Comm. Math. Phys.} \textbf{195} (1998), 195--211.
\bibitem{wtk} S.L. Woronowicz, Tannaka--Krein duality for compact matrix pseudogroups. Twisted $SU(N)$ groups, \emph{Invent. Math.} \textbf{93} (1988), 35--76.
\end{thebibliography}
\end{document}